\documentclass[11pt]{article}
\usepackage[margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{pdftitle={Algebraic independence of pi, log 2, Catalan's constant and Dirichlet L-values},pdfauthor={Marcos Costa Santos Carreira}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{citedthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{observation}[theorem]{Observation}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Gm}{\mathbb{G}_{m}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\MT}{\mathrm{MT}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\gl}{\mathfrak{gl}}
\providecommand{\cO}{\mathcal{O}}
\providecommand{\R}{\mathbb{R}}

\title{Algebraic independence of $\pi$, $\log 2$, Catalan's constant and Dirichlet $L$-values}
\author{Marcos Costa Santos Carreira\\ \texttt{marcoscscarreira@gmail.com}}
\date{Version 6, 31 December 2026; version 1, 14 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that Catalan's constant is transcendental over the field generated by the periods of 1-motives, assuming two results of the preprints that OpenAI released on 12 December 2026: a lower bound for the transcendence degree of periods by the dimension of the Galois image, and the Mumford--Tate conjecture for abelian varieties. Consequently pi, the logarithm of two and Catalan's constant are algebraically independent over the algebraic numbers. Catalan's constant is the value at two of the Dirichlet L-function of the nontrivial character modulo four, and the method extends to all non-critical values of primitive Dirichlet L-functions, the values at integers at least two whose parity is opposite to that of the character: under the same two assumptions they are algebraically independent over the field of periods of 1-motives. With the first assumption alone, pi, the logarithms of the cyclotomic units of a given level and the non-critical values of the characters whose conductor divides that level are algebraically independent over the algebraic numbers; in particular pi, the logarithm of two, Catalan's constant and the value of the Riemann zeta function at three are. The main step compares the eigenvalues of a Frobenius element on the Lie algebras of two Galois images; for the L-values it counts one dimension of the Galois image for each value. The comparison of the 2-adic realization of mixed Tate motives with their Betti realization follows from a theorem of Ayoub. With a published theorem of Pohlmann on abelian varieties with complex multiplication in place of the second, the first shows that Catalan's constant is transcendental over the field generated by pi and the logarithms of all algebraic numbers, and that the non-critical L-values are algebraically independent over that field. From a theorem of the same release on rational approximations to periods of curves we deduce that the irrationality exponent of Catalan's constant is two. The algebraic independence and the value of the irrationality exponent also follow from theorems of the release's formalization in the proof assistant Lean; we formalized these deductions and checked them in Lean. When publishing, we found similar papers and proofs; we cite them in the introduction.
\end{abstract}

\section{Introduction}\label{sec:intro}

Catalan's constant is
\[
  G=\sum_{k\ge0}\frac{(-1)^k}{(2k+1)^2}=1-\frac1{3^2}+\frac1{5^2}-\cdots=0.9159655941\ldots
\]
We write $\Qbar$ for the field of algebraic numbers in $\C$, and $F_1$ for the subfield of $\C$ generated over $\Qbar$ by the periods of all $1$-motives over $\Qbar$ (Section~\ref{sec:notation}); it contains $\pi$ and the logarithms of the nonzero algebraic numbers. The irrationality exponent $\mu(x)$ of an irrational real number $x$ is the supremum of the real numbers $w$ for which there are infinitely many pairs of integers $(p,q)$ with $q\ge1$ and $0<|x-p/q|<q^{-w}$; by Dirichlet's approximation theorem $\mu(x)\ge2$.

Rivoal and Zudilin \cite{RZ} proved partial results on the irrationality of the values $\beta(2k)=\sum_{n\ge0}(-1)^n/(2n+1)^{2k}$, $k\ge1$, of Dirichlet's beta function, and Zudilin \cite{Zu} studied second-order Ap\'ery-like recurrences for $G=\beta(2)$; neither gives the irrationality of $G$ \cite{Zu}. The irrationality of $G$ was proved in September 2026 \cite{OAIcat}, by comparing two bounds for a sequence of determinants. The same comparison gives upper bounds for $\mu(G)$ with explicit constants: $10^8$ by Jha \cite{Jha}, $8\,127$ and then $295$ by Litsey \cite{Litsey,LitseyB}, $280.59$ by the author \cite{MCSC}, $270$ by Litsey \cite{LitseyB}, and $238.98$ by Litsey \cite{LitseyC}. The irrationality exponent of $\pi$ was shown to be $2$ in \cite{OAIpi}.

On 12 December 2026 OpenAI released twelve preprints dated 11 December 2026 on periods and transcendence, together with a formalization of part of their results in Lean \cite{Repo}. A period is a complex number obtained by integrating an algebraic differential form over a domain defined by algebraic equations, all with algebraic coefficients; $\pi$, $\log2$ and $G$ are periods. None of the preprints has been refereed. Our results are conditional on statements of two of them, which we quote in Section~\ref{sec:cited} as Theorems~\ref{thmA} and~\ref{thmC}: the period orbit bound of \cite{Mono} and the Mumford--Tate conjecture for abelian varieties of \cite{MTpre}. We also use a comparison of the $2$-adic realization of mixed Tate motives with their Betti realization, which \cite{OddZ} proves; we deduce it from a theorem of Ayoub and the work of Cisinski and D\'eglise (Proposition~\ref{prop:real}).

\begin{theorem}\label{thm:main}
Assume Theorems~\ref{thmA} and~\ref{thmC}. Then $G$ is transcendental over $F_1$.
\end{theorem}

\begin{corollary}\label{cor:main}
Assume Theorem~\ref{thmA}. Then $\pi$, $\log 2$ and $G$ are algebraically independent over $\Qbar$. In particular $G$ is transcendental, $G/\pi^2$ is irrational, and $G\notin\Qbar(\pi,\log2)$.
\end{corollary}

Catalan's constant is $L(2,\chi_{-4})$, the value at $2$ of the Dirichlet $L$-function of the character $\chi_{-4}$ modulo $4$. For a primitive Dirichlet character $\chi$ and an integer $n\ge2$ with $\chi(-1)=(-1)^n$, the value $L(n,\chi)$ is an algebraic multiple of $\pi^n$ (Lemma~\ref{lem:span}). The values with $\chi(-1)=(-1)^{n-1}$ are called non-critical; $G$ and the values $\zeta(n)$ for odd $n\ge3$ are among them. The proof of Theorem~\ref{thm:main} extends to all of them.

\begin{theorem}\label{thm:LF1}
Assume Theorems~\ref{thmA} and~\ref{thmC}. The values $L(n,\chi)$, for $n\ge2$ and $\chi$ a primitive Dirichlet character with $\chi(-1)=(-1)^{n-1}$, are algebraically independent over $F_1$.
\end{theorem}

\begin{theorem}\label{thm:LQbar}
Assume Theorem~\ref{thmA}. Let $N\ge1$ and $n_0\ge2$, and let $A$ be a subset of $\{1,\dots,N-1\}$ such that the numbers $\log|1-e^{2\pi ia/N}|$, $a\in A$, form a basis of the $\Q$-vector space spanned by all $\log|1-e^{2\pi ia/N}|$, $1\le a\le N-1$. Then $\pi$, the numbers $\log|1-e^{2\pi ia/N}|$ for $a\in A$, and the values $L(n,\chi)$ for $2\le n\le n_0$ and $\chi$ primitive with conductor dividing $N$ and $\chi(-1)=(-1)^{n-1}$, are algebraically independent over $\Qbar$.
\end{theorem}

\begin{corollary}\label{cor:N4}
Assume Theorem~\ref{thmA}. Then $\pi$, $\log2$, $G$ and $\zeta(3)$ are algebraically independent over $\Qbar$.
\end{corollary}

Theorem~\ref{thm:LF1} contains Theorem~\ref{thm:main}. Corollary~\ref{cor:main}, Theorem~\ref{thm:LQbar} and Corollary~\ref{cor:N4} do not use Theorem~\ref{thmC} (Propositions~\ref{prop:direct} and~\ref{prop:Qdense}). Theorem~\ref{thmA} alone also gives the transcendence of $G$ over the field generated by the periods of the $1$-motives whose abelian part has complex multiplication, which contains $\pi$ and the logarithms of all nonzero algebraic numbers (Theorem~\ref{thm:cm} and Corollary~\ref{cor:logs}), and the algebraic independence of the non-critical values over the same field (Corollary~\ref{cor:LCM}); there Theorem~\ref{thmC} is replaced by a published theorem of Pohlmann \cite{Pohlmann}, as stated by Jossen \cite{Jossen}. The release also contains formal theorems, proved in Lean, from which we deduce two further statements (Section~\ref{sec:formalproofs}). The first uses a theorem on rational approximations to periods of curves (Theorem~\ref{rel:approx}) and the irrationality of $G$ \cite{OAIcat}; the second uses a theorem on the algebraic independence of Dirichlet $L$-values over $F_1$ (Theorem~\ref{rel:dirichlet}). We found no proof in prose of either among the released preprints.

\begin{theorem}\label{thm:exponent}
Assume Theorem~\ref{rel:approx}. Then $\mu(G)=2$.
\end{theorem}

\begin{theorem}\label{thm:formal}
Assume Theorems~\ref{rel:logs}, \ref{rel:dirichlet} and~\ref{rel:F1}. Then $\pi$, $\log2$ and $G$ are algebraically independent over $\Qbar$, and so are $\pi$, $\log2$, $G$ and $\zeta(3)$.
\end{theorem}

The deductions of Theorems~\ref{thm:exponent} and~\ref{thm:formal} are formalized in Lean and checked inside the released formalization, with the standard axioms only (Appendix~A). The formal theorems of the release on which they rest are proved in Lean, so the statements of Theorems~\ref{thm:exponent} and~\ref{thm:formal}, which use only standard notions, are proved in Lean. Theorem~\ref{thm:LF1} is Theorem~\ref{rel:dirichlet} proved in prose, and Corollary~\ref{cor:N4} is the second statement of Theorem~\ref{thm:formal} proved in prose; Appendix~B describes the Lean proof of Theorem~\ref{rel:dirichlet}.

\paragraph{The proof of Theorem~\ref{thm:main}.} Let $V$ be the motive of functions of length at most two on the paths from $-1$ to $i$ on the projective line minus $0$, $1$ and $\infty$; its periods lie in $\Qbar(\pi,\log2,G)$. Theorem~\ref{thmA} bounds the transcendence degree of the periods of a suitable system from below by the dimension of its Galois image. For $V$ that image has dimension three, by two arithmetic facts: the unit $1+i$ is not a root of unity, and a two-dimensional subquotient of $V$ with period $\Li_2(i)-\Li_2(-1)=\pi^2/16+iG$ is a nonsplit extension, because $G\ne0$. A comparison theorem of Ayoub between Betti and $\ell$-adic realizations, combined with the $\ell$-adic realization of Cisinski and D\'eglise, lets the $2$-adic realization detect these classes (Proposition~\ref{prop:real}). A construction of Beilinson, in the form given by Deligne and Goncharov \cite{DG}, together with a suspension step taken from \cite{OddZ}, for which we give a complete proof (Appendix~C), shows that $V$ is a system of the required kind.

If $G$ were algebraic over $F_1$, it would be algebraic over the field of periods of a finite sum $M$ of $1$-motives. Theorem~\ref{thmC}, applied to the abelian part of $M$, theorems of Bogomolov and Jossen, and an inequality of Andr\'e bound the transcendence degree of the periods of $M$ from above by the dimension of the Galois image of $M$. The main step (Proposition~\ref{prop:jump}) shows that the Galois image of $M\oplus V$ is larger than that of $M$: a unipotent element of the Galois image of a $1$-motive lowers the weight by at most two, the element attached to the dilogarithm of $i$ lowers it by four, and the eigenvalues of a Frobenius element on the two Lie algebras tell these apart.

\paragraph{The proof of Theorem~\ref{thm:LF1}.} The motive $V$ is replaced by the motive of functions on the depth-one quotient, in the sense of Deligne and Goncharov \cite[\S6]{DG}, of the torsor of paths from the tangential base point at $0$ to the tangential base point at $1$ on the projective line minus $0$, $\infty$ and the $N$-th roots of unity. Its periods are polylogarithms at roots of unity, which a finite Fourier transform expresses through powers of $\pi$ and the values $L(n,\chi)$. Its Galois image is abelian, and by a theorem of Deligne and Goncharov \cite[Th\'eor\`eme 6.8]{DG} it has, in weight $2n$, one dimension for each non-critical value $L(n,\chi)$ with conductor dividing $N$. Ryan \cite[Proposition 3.1]{Ryan} shows, following \cite{OddZ}, that this motive is a system of the kind to which Theorem~\ref{thmA} applies. A Frobenius element has eigenvalues of absolute value $q^n$ on these directions and of absolute value at most $q$ on the Lie algebra of the Galois image of a $1$-motive, so adding the motive to a $1$-motive enlarges the Galois image by at least the number of these values.

\paragraph{Related work.} We developed these results independently, and found the following similar papers and proofs when publishing. From the same release, 0xOsprey derived in Lean the algebraic independence of $\pi$, $\log2$ and $G$ \cite{Osprey1}, and extended it to a family that also contains Gieseking's constant and the multiple zeta values of weight at least three, among them $\zeta(3)$ \cite{Osprey2}; a Lean development of the transcendence of $G$ from the same release is in \cite{Aravind}. Goel \cite{Goel} deduces the transcendence of $G$ and the algebraic independence over $\Qbar$ of $\pi$, the logarithms of the primes and the non-critical primitive Dirichlet $L$-values from the period conjecture for mixed Tate motives over number fields, which he proves in \cite{GoelPC} from the period orbit bound, the realization comparison of \cite{OddZ} and the theorem of Kupers, Rudenko and Sierra identifying the Goncharov and motivic Lie coalgebras; the proof follows the same steps as ours for the whole category, with that theorem for generation. In a second preprint \cite{GoelMod}, Goel proves the algebraic independence of the non-critical values of modular $L$-functions over the field generated by the periods of pure motives and of mixed Tate motives; his argument compares Hodge types at the step where Proposition~\ref{prop:count} compares Frobenius eigenvalues, and uses in addition a theorem of the release identifying the Galois image with the Mumford--Tate group \cite[Corollary 2.2]{GoelMod}.

Wang \cite{Wang} proves the algebraic independence of $\pi$ and $G$ under the period orbit bound of \cite{Mono} and the realization comparisons of \cite{OddZ}, by a route close to that of Proposition~\ref{prop:direct}, through the dilogarithm motive of Dupont and Fres\'an \cite{DF} at the point $i$; Eskandari, Murty and Nemoto \cite{EMN} give a geometric construction of a two-dimensional mixed motive over $\Q$ with $G$ as a period. The preprint \cite{Twin}, dated 13 December 2026, proves the algebraic independence of $\pi$, $\log2$, the even Dirichlet beta values and the odd zeta values under the period orbit bound and the comparison results of \cite{OddZ,GoelPC}, from paths between $-1$ and $i$: for each $k$ it isolates a two-dimensional subquotient of the path motive with period $\Li_k(i)-\Li_k(-1)$. This contains Corollary~\ref{cor:N4}, and is close to the route of Section~\ref{sec:V} and, at $N=4$, of Section~\ref{sec:L}; the proof of Lemma~\ref{lem:E} follows its construction; it also deduces $\mu(G)=2$ from the approximation theorem of the release, as in Theorem~\ref{thm:exponent}. Ryan \cite{Ryan}, under the same period orbit bound, proves that the period map is injective, after extending scalars to $\Qbar$, on the motivic periods of the fundamental groupoid of the projective line minus $0$, $\infty$ and the $N$-th roots of unity, for every $N$; he notes that results on Dirichlet $L$-values, for instance Catalan's constant at $N=4$, should follow, and does not write them out. Section~\ref{sec:L} was written after we had read \cite{Goel,GoelPC,Ryan}; it uses Ryan's presentation of the path motives, and Theorem~\ref{thm:LQbar} is a result of the kind he describes. None of \cite{Goel,GoelPC,GoelMod,Ryan,Twin} states a result over $F_1$. The results over $F_1$ that we found are deductions in Lean from Theorem~\ref{rel:dirichlet}: Han and Mao \cite{HanMao} obtain the algebraic independence of the even Dirichlet beta values over the field generated by $F_1$ and the multiple zeta values, and Li Xiang \cite{LiX} uses the same theorem for a family that also contains values of the Gamma function.

The Lean repository \cite{Li2T} derives from the release the algebraic independence of $\pi$ and $G$, in one proof from the theorem on Dirichlet $L$-values and in another from the period orbit bound of \cite{Mono}, and treats the dilogarithms of other algebraic points; it credits \cite{Goel} for stronger results. Further Lean developments from the release prove the algebraic independence of $\pi$ and $G$ \cite{Jiang}, and the transcendence of $G$ over $\Qbar(\pi)$ together with $\mu(G-c\pi^2)=2$ for rational $c$ \cite{Guevara}. We also found the Lean repository \cite{Kosters}, which states $\mu(G)=2$, together with further approximation properties of $G$, taking as hypotheses that $G$ lies in the field of iterated integrals on curves and the approximation theorems of the release. We found two other statements of Theorem~\ref{thm:exponent}, in \cite[Theorem 4]{Twin} and in \cite{Guevara}, the second for every rational shift $G-c\pi^2$.

\paragraph{Organization.} Section~\ref{sec:notation} fixes notation and records the dilogarithm at $i$. Section~\ref{sec:cited} quotes the results we use and proves the comparison of the Betti and $2$-adic realizations of mixed Tate motives (Section~\ref{sec:realization}). Section~\ref{sec:V} studies the motive $V$, Section~\ref{sec:onemot} the periods of $1$-motives, and Section~\ref{sec:proofmain} proves Theorem~\ref{thm:main} and Corollary~\ref{cor:main}. Section~\ref{sec:L} proves Theorems~\ref{thm:LF1} and~\ref{thm:LQbar} and Corollary~\ref{cor:N4}. Section~\ref{sec:cm} proves Theorem~\ref{thm:cm} and Corollary~\ref{cor:LCM}, which do not use Theorem~\ref{thmC}. Section~\ref{sec:formalproofs} proves Theorems~\ref{thm:exponent} and~\ref{thm:formal}. Section~\ref{sec:remarks} contains remarks and Section~\ref{sec:conclusion} the conclusion. Appendix~A describes our Lean formalization and its check, Appendix~B the Lean proof of Theorem~\ref{rel:dirichlet} in the release, and Appendix~C proves the suspension step used in Section~\ref{sec:presentation}.

\section{Notation and the dilogarithm at \texorpdfstring{$i$}{i}}\label{sec:notation}

We write $G$ for Catalan's constant; algebraic groups carry subscripts, such as $G_U$ below. For a system $U$ with Betti and de Rham realizations, $c_U$ denotes the matrix of the comparison isomorphism in rational Betti and algebraic de Rham bases, and $\Qbar(c_U)$ the field generated over $\Qbar$ by its entries. For a $1$-motive $M$ over $\Qbar$ in the sense of Deligne \cite[\S10]{DeligneIII}, the entries of $c_M$ are the periods of $M$; $F_1$ is the field generated over $\Qbar$ by the periods of all $1$-motives over $\Qbar$. Let $\mathcal F$ be the field generated over $\Qbar$ by the iterated integrals of one-forms $\sum f\,dg$ on smooth affine curves over $\Qbar$, along piecewise $C^1$ paths with algebraic endpoints. For a system $U$ over a number field $k$ with a $2$-adic realization, $G_U$ denotes the identity component of the Zariski closure of the image of $\operatorname{Gal}(\Qbar/k)$ in the general linear group of the $2$-adic realization, in Betti coordinates; replacing $k$ by a finite extension does not change $G_U$.

Catalan's constant is the imaginary part of the dilogarithm at the imaginary unit. With the principal branch of the dilogarithm $\Li_2(z)=\sum_{k\ge1}z^k/k^2$ on the closed unit disk,
\begin{equation}\label{eq:li2i}
  \Li_2(i)=-\frac{\pi^2}{48}+iG ,
\end{equation}
since the real part is $\sum_{k\ge1}\cos(\pi k/2)/k^2=\tfrac14\sum_{m\ge1}(-1)^m/m^2=-\pi^2/48$ and the imaginary part is $\sum_{k\ge1}\sin(\pi k/2)/k^2=G$.

Two proofs below end with the same tower argument.

\begin{lemma}\label{lem:tower}
Let $L\subseteq\C$ be a field containing $\Qbar$. Let $a_1,\dots,a_r\in L$ be algebraically independent over $\Qbar$, and let $b_1,\dots,b_s\in\C$ be algebraically independent over $L$. Then $a_1,\dots,a_r,b_1,\dots,b_s$ are algebraically independent over $\Qbar$.
\end{lemma}

\begin{proof}
Let $P\in\Qbar[X_1,\dots,X_r,Y_1,\dots,Y_s]$ with $P(a,b)=0$, and write
\[
  P=\sum_\nu c_\nu(X)\,Y^\nu ,
\]
the sum running over multi-indices $\nu$. Since $c_\nu(a)\in L$, the relation $\sum_\nu c_\nu(a)b^\nu=0$ is a polynomial relation for $b$ over $L$, so $c_\nu(a)=0$ for every $\nu$. Since $a$ is algebraically independent over $\Qbar$, every $c_\nu$ is zero, and $P=0$.
\end{proof}

\section{Results used}\label{sec:cited}

\subsection{Two results of the released preprints}

The following systems are those of \cite[Sections 5.3 and 8.1]{Mono}: they are built over a number field containing $\sqrt{-1}$ from Tate objects, the cohomology of smooth quasi-projective varieties and the cohomology of such varieties relative to smooth divisors, by finite direct sums, tensor products and subquotients, with all maps compatible with the Betti mixed Hodge structures, the algebraic de Rham realizations and the $2$-adic realizations under comparison. We call them compatibly presented systems, as in \cite{Mono}.

\begin{citedthm}[{period orbit bound, \cite[Theorem 7.3]{Mono}}]\label{thmA}
Let $U$ be a compatibly presented system over a number field. Then $G_U$ is defined over $\Q$ in Betti coordinates, and $\trdeg_{\Qbar}\Qbar(c_U)\ge\dim G_U$.
\end{citedthm}

\begin{remark}\label{rem:thmA}
In \cite{Mono}, at a number field point, the proof of Theorem~\ref{thmA} uses three groups of results of the same preprint. The actual orbit estimate, in its section on the arithmetic orbit span, descends the group to $\Q$. The mean order bound and the fixed line test are in its section on mean orders of vanishing. Two general theorems, on flag states and on the comparison of transverse filtrations, are stated in its section on measuring two filtrations. The flag-state calculus is built on the sections of \cite{Mono}'s companion preprint on adelic comparison for tensors and Hodge filtrations that construct thermal data, states, residues and Hodge grids. The proof of the comparison theorem occupies the second half of \cite{Mono} and uses that preprint and the preprint on arithmetic tensor geometry; the second of these uses earlier preprints of OpenAI on tensors (September--November 2026).

We read the proof of Theorem~\ref{thmA} from these results, together with the deductions in the sections on sizes, on the orbit span and on mean orders of vanishing, at a number field point, and found no gap: the inequalities used there follow from the size formula of the theorem on flag states and from the rules for arrows and residues as stated. We did not check the theorem on flag states, the comparison theorem or the adelic preprint.

Applied to the Kummer $1$-motive $[\Z\to\Gm,\ 1\mapsto2]$, which is compatibly presented by Proposition~\ref{prop:h3a} and whose $2$-adic Galois image has dimension two by Kummer theory, Theorem~\ref{thmA} gives the algebraic independence of $\pi$ and $\log2$, a well-known open problem.
\end{remark}

\begin{citedthm}[{Mumford--Tate conjecture for abelian varieties, \cite[Theorem ``Mumford--Tate conjecture'']{MTpre}}]\label{thmC}
For every abelian variety $A$ over a number field and every prime $\ell$, the identity component of the Zariski closure of the $\ell$-adic Galois image of $A$ equals $\MT(A)_{\Q_\ell}$ in Betti coordinates, where $\MT(A)$ is the Mumford--Tate group of the Hodge structure $H_1(A(\C),\Q)$.
\end{citedthm}

\begin{remark}\label{rem:thmC}
We use Theorem~\ref{thmC} only for $\ell=2$, in Proposition~\ref{prop:h3b}. Write $M_A=\MT(A)$ and $D$ for the identity component at $\ell=2$. In \cite{MTpre} the equality $D=(M_A)_{\Q_2}$ is proved in the section on the reduction to the normalizer criterion, and the passage to other primes uses Larsen and Pink, which we do not need.

That proof uses the following results. First, $D\subseteq(M_A)_{\Q_2}$, the two groups have the same connected center and the same commutant, by Deligne's theorem on absolute Hodge cycles \cite[Proposition 2.9(b) and Main Theorem 2.11]{DeligneHC}, a lemma of Commelin \cite[Lemma 4.18]{Commelin} and the theorems of Faltings \cite[\S5, S\"atze 3--4 and Korollar 1]{Faltings}. Second, the orbit estimate \cite[Theorem 6.1]{Mono}, applied to the system $\operatorname{End}(W)^{\oplus r}$, $W=H_1(A(\C),\Q)$, $r=\dim\operatorname{End}(W)$, presented through $H^2$ of the square of an affine curve. It gives a subspace $S$ over $\Q$ whose base change to $\Q_2$ is spanned by the conjugations $u\mapsto gug^{-1}$, $g$ in the Galois image, and a group $R$ over $\Q$ with $R_{\Q_2}=D$. Third, a normalizer criterion, proved in \cite{MTpre} by an interpolation determinant at Hecke points of a Siegel modular variety. It shows that $M_A$ normalizes every almost simple factor of the derived group of $R$, and hence $D=(M_A)_{\Q_2}$. The orbit estimate rests on the results of \cite{Mono} and of its companion preprints that Theorem~\ref{thmA} uses (Remark~\ref{rem:thmA}), the theorems on flag states and on the comparison of transverse filtrations among them; the proof of the normalizer criterion cites only published works.

We read the deduction of $D=(M_A)_{\Q_2}$ from these results and found no gap. We did not check the proof of the normalizer criterion. The preprint \cite{MTpre} also proves the analogue of Theorem~\ref{thmC} for $1$-motives, by proving again the reduction of Jossen; we use Jossen's published theorem instead (Theorem~\ref{thm:jossen}).
\end{remark}

\subsection{Results from the literature}

\begin{theorem}[{Andr\'e \cite[2.1]{AndreConj}, as stated by Bertolin \cite[p.~205]{Bertolin}}]\label{thm:andre}
For a $1$-motive $M$ over a subfield $K$ of $\C$, $\trdeg_{\Q}K(c_M)\le\dim\MT(M)+\trdeg_{\Q}K$.
\end{theorem}

\begin{theorem}[{Ayoub and Barbieri-Viale \cite[Theorem 5.6, \S\S6.2, 6.6, Lemma 6.7]{ABV}; Huber and W\"ustholz \cite[Theorem A.7, Section 13.2]{HW}}]\label{thm:abv}
Over a field $k$ of characteristic zero, the category of $1$-motives is equivalent to Nori's diagram category of the pairs $(C,Z)$, where $C$ is a smooth affine curve over $k$ and $Z$ a finite set of closed points of $C$, and every object is a subquotient of a finite direct sum of the motives $H^1(C,Z)$. Nori's universal property gives an exact faithful functor to mixed realizations (the Betti realization with its mixed Hodge structure, the de Rham realization and the $\ell$-adic realizations with their Galois actions, with the comparison isomorphisms), which on the pairs $(C,Z)$ agrees with the realization of the $1$-motive of the pair.
\end{theorem}

\begin{theorem}[{Jossen \cite[Theorem 1]{Jossen}; Pohlmann \cite{Pohlmann}, as stated in \cite[Introduction]{Jossen}}]\label{thm:jossen}
Let $M$ be a $1$-motive over a number field $k$ and $\ell$ a prime. Say that the Mumford--Tate conjecture holds for $M$ at $\ell$ if the image of $\operatorname{Gal}(\Qbar/k)$ in $\mathrm{GL}(V_\ell M)$ has an open subgroup that is contained in $\MT(M)(\Q_\ell)$ and open in it, via the comparison isomorphism. Then the Lie algebra of this image is contained in $\Lie\MT(M)\otimes\Q_\ell$, and the two have the same intersection with the endomorphisms that lower the weight. The Mumford--Tate conjecture holds for $M$ at $\ell$ if and only if it holds for the abelian variety $\mathrm{gr}^W_{-1}M$ at $\ell$. It holds for abelian varieties of CM type.
\end{theorem}

\begin{theorem}[{Bogomolov \cite{Bogomolov}, with extensions by Serre, as stated by Cadoret and Moonen \cite[1.2]{CadM}}]\label{thm:bogomolov}
Let $A$ be an abelian variety over a number field and $\ell$ a prime. The image of the Galois group in $\mathrm{GL}(V_\ell A)$ is open in the group of $\Q_\ell$-points of its Zariski closure. In particular the Lie algebra of this image is the Lie algebra of the Zariski closure.
\end{theorem}

\subsection{Realizations of mixed Tate motives}\label{sec:realization}

Let $F_0$ be a number field with an embedding $\sigma:F_0\to\C$, let $F_0^{\rm alg}$ be the algebraic closure of $F_0$ in $\C$, and let $\ell$ be a prime. We write $\mathrm{DM}(F_0)$ for Voevodsky's triangulated category of geometric motives over $F_0$ with rational coefficients and $\mathrm{MT}(F_0)\subset\mathrm{DM}(F_0)$ for the abelian category of mixed Tate motives, the heart of a t-structure on the triangulated subcategory generated by the objects $\Q(n)$ \cite[1.1]{DG}. Every object of $\MT(F_0)$ has a finite weight filtration whose graded pieces are finite sums of objects $\Q(n)$ \cite[1.1]{DG}.

For a field $k$ and a ring $\Lambda$ we write $\mathrm{DA}^{\rm\acute et}(k;\Lambda)$ for the category of \'etale motives without transfers with coefficients in $\Lambda$, denoted $\mathrm{SH}^{\rm\acute et}(k;\Lambda)$ in \cite{Ayo24}, and $\mathrm{DA}^{\rm\acute et}_{\rm ct}(k;\Lambda)$ for its thick subcategory generated by the motives $M(X)(n)$, $X$ smooth over $k$, $n\in\Z$. For $\Lambda=\Q$ the homotopy category of $\mathrm{DA}^{\rm\acute et}_{\rm ct}(k;\Q)$ is equivalent to $\mathrm{DM}(k)$, and $\mathrm{DA}^{\rm\acute et}(k;\Q)$ is equivalent to the category of $h$-motives of Cisinski and D\'eglise with rational coefficients \cite[\S1.1]{Tubach}, \cite[Th\'eor\`eme B.1]{AyoubEt}, \cite[Theorem 5.4.2]{CDe}.

With integral coefficients, Ayoub's functor from $\mathrm{DA}^{\rm\acute et}(k;\Z)$ to \'etale motives with transfers \cite[Th\'eor\`eme B.1]{AyoubEt}, followed by the functor to $h$-motives \cite[Theorem 5.4.5]{CDe}, attaches to an \'etale motive $M$ an $h$-motive, which we denote by the same letter; it commutes with reduction modulo $\ell^r$. For a torsion ring $\Lambda=\Z/\ell^r$, the functor $N\mapsto N\otimes\mathbf 1$ ($\mathbf 1$ the unit motive), from the derived category of \'etale sheaves of $\Lambda$-modules on $k$, is an equivalence onto $\mathrm{DA}^{\rm\acute et}(k;\Lambda)$ \cite[Th\'eor\`eme 4.1]{AyoubEt} and onto $\mathrm{DM}_h(k;\Lambda)$ \cite[Corollary 5.4.6]{CDe}. When $k$ is algebraically closed, the \'etale sheaves of $\Lambda$-modules on $k$ are the $\Lambda$-modules.

We use two realizations. The \emph{Betti realization} $B^*:\mathrm{DA}^{\rm\acute et}(\C;\Lambda)\to\mathrm{Mod}_\Lambda$ of Ayoub is induced by analytification \cite[Construction 6.8]{Ayo24}, after \cite{AyoubBetti}; on the motive of a smooth complex variety $X$ it computes the singular cohomology of $X(\C)$. On $\MT(F_0)$ we put $\omega_B=H^0\circ B^*\circ\sigma^*$.

The \emph{$\ell$-adic realization} $\rho_\ell$ of Cisinski and D\'eglise is a triangulated monoidal functor from $h$-motives with rational coefficients over $F_0$ to the category $D^b_c(F_0,\Q_\ell)$ of constructible $\Q_\ell$-sheaves on $\operatorname{Spec}F_0$ (up to idempotent completion), compatible with the six operations \cite[Theorem 5.9.21]{CDe}. It is obtained from an integral realization: a constructible $h$-motive $M$ with integral coefficients goes to the system of the objects $M/\ell^r$ in the categories $\mathrm{DM}_h(F_0;\Z/\ell^r)\simeq D^b_c(F_0,\Z/\ell^r)$, which is an object of $D^b_c(F_0,\Z_\ell)$ \cite[5.9.17, Proposition 5.9.18]{CDe}, and $\Q_\ell$-coefficients are obtained by tensoring with $\Q$ \cite[5.9.19--5.9.21]{CDe}. The objects of $D^b_c(F_0,\Q_\ell)$ concentrated in degree $0$ are the continuous representations of $\operatorname{Gal}(F_0^{\rm alg}/F_0)$ on finite-dimensional $\Q_\ell$-vector spaces, and morphisms of degree one between such objects are classes in continuous Galois cohomology.

Over an algebraically closed field $K$ of characteristic zero, Ayoub defines the $\ell$-adic realization $R_\ell$ of an object $M$ of $\mathrm{DA}^{\rm\acute et}_{\rm ct}(K;\Z)$ by taking the $\ell$-adic completion of $M$ and the rigidity equivalence of Bachmann between $\ell$-complete \'etale motives and $\ell$-complete complexes of abelian groups \cite[Construction 6.2]{Ayo24}, after \cite{Bac21}; $R_\ell(M)$ is a perfect complex of $\Z_\ell$-modules, and $R_\ell$ is symmetric monoidal.

\begin{lemma}\label{lem:agree}
Let $K$ be an algebraically closed field of characteristic zero and $M$ an object of $\mathrm{DA}^{\rm\acute et}_{\rm ct}(K;\Z)$. Then the $\ell$-adic realization of $M$ of Cisinski and D\'eglise is the system $(R_\ell(M)\otimes\Z/\ell^r)_{r\ge1}$, naturally in $M$ and compatibly with tensor products.
\end{lemma}

\begin{proof}
We have to compare, for each $r$, the reduction of $R_\ell(M)$ modulo $\ell^r$ with the object of $D^b_c(K,\Z/\ell^r)$ that corresponds to $M/\ell^r$. The $\ell$-adic completion of $M$ has reduction $M/\ell^r$ modulo $\ell^r$, and the equivalence of Bachmann is the canonical functor from $\ell$-complete \'etale sheaves on the small \'etale site of $K$ to $\ell$-complete \'etale motives \cite[Theorem 6.6]{Bac21}, \cite[Theorem 2.10.4]{AGV22}. Since $K$ is algebraically closed, these sheaves are $\ell$-complete complexes of abelian groups and the functor is $N\mapsto N\otimes\mathbf 1$; modulo $\ell^r$ it is the equivalence $N\mapsto N\otimes\mathbf 1$ from complexes of $\Z/\ell^r$-modules onto $\mathrm{DA}^{\rm\acute et}(K;\Z/\ell^r)$. So $R_\ell(M)\otimes\Z/\ell^r$ is the complex that this functor sends to $M/\ell^r$. The realization of Cisinski and D\'eglise uses the equivalence $N\mapsto N\otimes\mathbf 1$ onto $\mathrm{DM}_h(K;\Z/\ell^r)$, and the two equivalences correspond under the functor from \'etale motives to $h$-motives, which sends $N\otimes\mathbf 1$ to $N\otimes\mathbf 1$. The two objects of $D^b_c(K,\Z/\ell^r)$ therefore agree, compatibly with the transition maps in $r$. All functors involved are monoidal, which gives the compatibility with tensor products.
\end{proof}

\begin{lemma}\label{lem:exact}
Let $R$ be a triangulated functor from the triangulated subcategory of $\mathrm{DM}(F_0)$ generated by the objects $\Q(n)$ to a triangulated category with a t-structure, such that each $R(\Q(n))$ lies in the heart. Then $R$ maps $\MT(F_0)$ into the heart, and $H^0\circ R$ is exact on $\MT(F_0)$.
\end{lemma}

\begin{proof}
Let $A$ be an object of $\MT(F_0)$. We show by induction on the length of its weight filtration that $R(A)$ lies in the heart. If $A$ is pure it is a finite sum of objects $\Q(n)$. Otherwise there is a short exact sequence $0\to A'\to A\to A''\to0$ in $\MT(F_0)$ with $A'$ and $A''$ of shorter weight filtration. Since $\MT(F_0)$ is the heart of a t-structure, it gives a distinguished triangle $A'\to A\to A''\to A'[1]$, and $R$ gives a distinguished triangle whose outer terms lie in the heart; hence so does $R(A)$. For exactness, a short exact sequence in $\MT(F_0)$ gives a distinguished triangle, whose image under $R$ has all three terms in the heart, so the long exact sequence of $H^0$ reduces to a short exact sequence.
\end{proof}

\begin{proposition}\label{prop:real}
Let $F_0$ be a number field with an embedding $\sigma:F_0\to\C$, and $\ell$ a prime.
\begin{enumerate}
\item The functor $H^0\circ\rho_\ell$ is an exact tensor functor from $\MT(F_0)$ to continuous representations of $\operatorname{Gal}(F_0^{\rm alg}/F_0)$ on finite-dimensional $\Q_\ell$-vector spaces, the functor $\omega_B$ is an exact tensor functor to finite-dimensional $\Q$-vector spaces, and there is an isomorphism of tensor functors from $\omega_B\otimes\Q_\ell$ to the underlying $\Q_\ell$-vector spaces of $H^0\circ\rho_\ell$.
\item On objects built from the motives of smooth separated $F_0$-schemes of finite type by finite diagrams, $\rho_\ell$ and $B^*\circ\sigma^*$ compute \'etale cohomology over $F_0^{\rm alg}$ and singular cohomology of the complex points, and the isomorphism of (1) is induced by the comparison isomorphism between them.
\item If an extension of $\Q(0)$ by $\Q(n)$, $n\ge1$, in $\MT(F_0)$ comes from $c\in H^1_{\rm mot}(F_0,\Z(n))$, its realized class in $H^1(F_0,\Q_\ell(n))$ has a lift to $H^1(F_0,\Z_\ell(n))$ whose reduction modulo $\ell^a$ is the \'etale image of $c$ modulo $\ell^a$, for every $a\ge1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The realizations $\rho_\ell(\Q(n))$ and $B^*(\sigma^*\Q(n))$ are the Tate objects $\Q_\ell(n)$ and $\Q(n)$, concentrated in degree $0$. By Lemma~\ref{lem:exact}, $\rho_\ell$ and $B^*\circ\sigma^*$ map $\MT(F_0)$ into objects concentrated in degree $0$, and $H^0\circ\rho_\ell$ and $\omega_B$ are exact. They are tensor functors because $\rho_\ell$ and $B^*$ are monoidal and the tensor product of complexes concentrated in degree $0$ is concentrated in degree $0$.

It remains to compare the two functors. Let $M$ be in $\MT(F_0)$ and let $\pi:\operatorname{Spec}F_0^{\rm alg}\to\operatorname{Spec}F_0$. The underlying vector space of the Galois representation $H^0\rho_\ell(M)$ is the stalk $H^0\pi^*\rho_\ell(M)$, which is $H^0\rho_\ell(\pi^*M)$ because $\rho_\ell$ commutes with pullbacks \cite[Theorem 5.9.21]{CDe}. Choose an object $N$ of $\mathrm{DA}^{\rm\acute et}_{\rm ct}(F_0;\Z)$ and an idempotent of $N\otimes\Q$ with image $M$; this is possible because the constructible motives with rational coefficients are the idempotent completion of the constructible motives with integral coefficients tensored with $\Q$ \cite[5.9.20]{CDe}. By Lemma~\ref{lem:agree} with $K=F_0^{\rm alg}$, the integral realization of $\pi^*N$ is $R_{\ell,F_0^{\rm alg}}(\pi^*N)$. By \cite[Lemma 6.4]{Ayo24}, applied to the extension $F_0^{\rm alg}\subset\C$, this is $R_{\ell,\C}(\sigma^*N)$. By \cite[Proposition 6.10 and its proof]{Ayo24}, the symmetric monoidal functors $B^*(-)\otimes\Z_\ell$ and $R_{\ell,\C}$ on $\mathrm{DA}^{\rm\acute et}_{\rm ct}(\C;\Z)$ are equivalent, so $R_{\ell,\C}(\sigma^*N)\simeq B^*(\sigma^*N)\otimes\Z_\ell$. All these identifications are natural and monoidal. Tensoring with $\Q$ and applying the idempotent gives $\pi^*\rho_\ell(M)\simeq B^*(\sigma^*M)\otimes\Q_\ell$, naturally in $M$ and compatibly with tensor products, and taking $H^0$ gives (1).

(2) On the motive of a smooth $F_0$-scheme $X$, $R_\ell$ gives the limit of the \'etale cohomology complexes of $X_{F_0^{\rm alg}}$ with coefficients $\Z/\ell^r$ \cite[Construction 6.2]{Ayo24}, $B^*$ gives the singular cochains of $X(\C)$ \cite[Construction 6.8]{Ayo24}, and the equivalence in the proof of \cite[Proposition 6.10]{Ayo24} passes through analytification, which on \'etale sheaves of $\Z/\ell^r$-modules gives the comparison between \'etale and singular cohomology. Triangulated functors preserve finite diagrams, which gives (2).

(3) The class $c$ is a morphism $\Z\to\Z(n)[1]$ of integral motives over $F_0$. Its integral $\ell$-adic realization is a morphism of $\ell$-complete motives, that is, a compatible system of morphisms $\Z/\ell^r\to\Z/\ell^r(n)[1]$ \cite[Proposition 5.9.9]{CDe}, each the image of $c$ in $\mathrm{DM}_h(F_0;\Z/\ell^r)\simeq D(F_{0,\rm\acute et},\Z/\ell^r)$ \cite[Corollary 5.4.6]{CDe}, which is the \'etale image of $c$ modulo $\ell^r$. The system is a class in $H^1(F_0,\Z_\ell(n))=\varprojlim_rH^1(F_0,\Z/\ell^r(n))$, and the realized rational class is its image in $H^1(F_0,\Q_\ell(n))$, since $\Ext^1_{\MT(F_0)}(\Q(0),\Q(n))$ is the group of morphisms $\Q(0)\to\Q(n)[1]$ in $\mathrm{DM}(F_0)$ \cite[(1.1.4)]{DG}.
\end{proof}

\begin{remark}\label{rem:real}
Proposition~\ref{prop:real} is also stated and proved in \cite[Lemma ``\'Etale realization and integral extensions'' and Appendix A]{OddZ}, from the \'etale motives of Cisinski and D\'eglise. We use it in Propositions~\ref{prop:pres} and~\ref{prop:dense} and Lemma~\ref{lem:inj}. Assertion (3) is in \cite{CDe} for the realization constructed there. The comparison in (1) rests on \cite[Proposition 6.10]{Ayo24}, which Ayoub states as a reformulation of the classical comparison theorem between Betti and $\ell$-adic cohomology; Tubach points to its proof for this comparison \cite[\S1.2]{Tubach}. The preprint \cite{Ayo24} has not, as far as we know, been published. Lemma~\ref{lem:agree}, which identifies the $\ell$-adic realizations of \cite{Ayo24} and \cite{CDe}, is our own; we found no statement of it in \cite{CDe}, \cite{AyoubEt} or \cite{Ayo24}.

We did not find this comparison in the earlier literature that we read. In \cite{CDe} the $\ell$-adic realization is not compared with a Betti realization. Deligne and Goncharov take the mixed realizations from Huber \cite{Huber00}; they note that the literature on these realizations is not satisfactory and that an error in the proof of \cite[2.1.4]{Huber00} was corrected in an erratum \cite[1.5]{DG}, and in \cite[2.15(ii)]{DG} they assume that the Hodge realization of mixed Tate motives factors through realizations with $\ell$-adic components and comparison isomorphisms. Lecomte and Wach identify the Betti and de Rham components of Huber's realization with their own realizations, and their Betti realization with that of Ayoub \cite[Introduction and Proposition 4.4.2]{LW}; they do not treat $\ell$-adic realizations. Ayoub constructs \'etale realizations by a rigidity method \cite{AyoubEt} and Betti realizations \cite{AyoubBetti}, each compatible with the six operations, and compares his \'etale realization with that of Ivorra \cite[Proposition 5.9]{AyoubEt}; we found in these two papers no comparison of it with a Betti realization.
\end{remark}

\subsection{Formal theorems of the release}\label{sec:release}

The Lean formalization of the release \cite{Repo} contains the following theorems, proved in Lean; Appendix~A gives their Lean names.

\begin{theorem}\label{rel:approx}
Every irrational real number in $\mathcal F$ has irrationality exponent two.
\end{theorem}

\begin{theorem}\label{rel:logs}
$\pi$ and the logarithms of all prime numbers are algebraically independent over $\Qbar$.
\end{theorem}

\begin{theorem}\label{rel:dirichlet}
The values $L(n,\chi)$, for $n\ge2$ and $\chi$ a primitive Dirichlet character with $\chi(-1)=(-1)^{n-1}$, are algebraically independent over $F_1$.
\end{theorem}

\begin{theorem}\label{rel:F1}
$\pi$ and the logarithms of nonzero algebraic numbers lie in $F_1$.
\end{theorem}

The statements of Theorems~\ref{rel:approx} and~\ref{rel:logs} are fixed by challenge files published with the release, which a comparator tool checks against the compiled theorems; Theorem~\ref{rel:dirichlet} has no challenge file. The family of Theorem~\ref{rel:dirichlet} contains $G=L(2,\chi_{-4})$, the value at $2$ of the character modulo $4$, and $\zeta(3)=L(3,\mathbf 1)$, the value at $3$ of the trivial character, which is primitive of conductor $1$.

\section{The motive of paths to \texorpdfstring{$i$}{i}}\label{sec:V}

\subsection{Definition and periods}\label{sec:periods}

Let $F=\Q(i)$, $\mathcal{O}=\Z[i,\tfrac12]$, and $X=\mathbb{P}^1\setminus\{0,1,\infty\}$ over $F$, with the forms $\omega_0=dt/t$ and $\omega_1=dt/(1-t)$. Let $\Pi=\Pi(i,-1)$ be the motivic torsor of paths from the point $-1$ to the point $i$ of $X(F)$ in the sense of Deligne and Goncharov \cite[\S\S3--4]{DG}. The points $0,1,\infty,-1,i$ stay distinct modulo every prime of $\Z[i]$ not dividing $2$, since the differences $2$, $1+i$, $1-i$ are units of $\mathcal O$, so the motives below lie in the category $\MT(\mathcal{O})$ of mixed Tate motives over $\mathcal{O}$ \cite[\S\S1.4--1.7, 4]{DG}.

\begin{definition}\label{def:V}
$V$ is the motive of functions of length at most two on $\Pi$, that is, the weight-truncation $W_4\mathcal{O}(\Pi)$ in the notation of \cite[\S\S3.11--3.13]{DG}. It is an object of $\MT(\mathcal{O})$, with weight graded pieces $\Q(0)$, $\Q(-1)^{2}$ and $\Q(-2)^{4}$.
\end{definition}

The de Rham realization of $V$ has the basis of words of length at most two in $\omega_0,\omega_1$. The Betti realization is dual to the span of paths from $-1$ to $i$ modulo the third power of the augmentation ideal. The comparison pairs a path with a word through Chen's iterated integrals \cite[3.13]{DG}.

Let $\sigma$ be the straight segment from $-1$ to $i$; it lies in the closed unit disk and avoids $0$ and $1$. Let $\ell_0$ and $\ell_1$ be loops based at $-1$ that go once counterclockwise around $0$ and around $1$, respectively, and around no other puncture. For paths $p$ and $q$, with $q$ traversed first, the composition formula for iterated integrals reads
\begin{equation}\label{eq:comp}
  \int_{pq}\omega_{j_1}\cdots\omega_{j_n}=\sum_{a=0}^n\int_q\omega_{j_1}\cdots\omega_{j_a}\int_p\omega_{j_{a+1}}\cdots\omega_{j_n}.
\end{equation}

\begin{lemma}\label{lem:loops}
The integrals of the words of length at most two in $\omega_0,\omega_1$ along $\ell_0$ and $\ell_1$ lie in $\Q(\pi i,\log2)$.
\end{lemma}

\begin{proof}
The words of length one give $\int_{\ell_0}\omega_0=2\pi i$, $\int_{\ell_0}\omega_1=0$, $\int_{\ell_1}\omega_0=0$ and $\int_{\ell_1}\omega_1=-2\pi i$. For a loop $\ell$, the words $\omega_0\omega_0$ and $\omega_1\omega_1$ give half the squares of these, and the shuffle relation
\[
  \int_\ell\omega_0\omega_1+\int_\ell\omega_1\omega_0=\int_\ell\omega_0\int_\ell\omega_1
\]
reduces $\omega_0\omega_1$ to $\omega_1\omega_0$. Write $\int_\ell\omega_1\omega_0=\int_\ell L(t)\,dt/t$ with $L(t)=\int_{-1}^t\omega_1=\log2-\log(1-t)$, continued along $\ell$. On $\ell_0$ the function $\log(1-t)$ is single-valued inside the loop, so by residues $\int_{\ell_0}\omega_1\omega_0=2\pi i\,(\log2-\log1)=2\pi i\log2$. On $\ell_1$ the form $dt/t$ is holomorphic inside the loop and $\int_{\ell_1}\omega_0=0$. We write $\int_{\ell_1}\omega_0\omega_1=\int_{\ell_1}\bigl(\log t-\log(-1)\bigr)\,dt/(1-t)$, with $\log t$ single-valued inside the loop. Since $dt/(1-t)$ has residue $-1$ at $t=1$, residues give $\int_{\ell_1}\omega_0\omega_1=-2\pi i\,(\log1-\log(-1))=2\pi i\log(-1)$, which lies in $\Q(\pi i)$ for every choice of $\log(-1)\in\pi i(2\Z+1)$.
\end{proof}

\begin{lemma}\label{lem:field}
Let $c_V$ be the matrix of the comparison isomorphism of $V$ in rational Betti and algebraic de Rham bases. Then $\Qbar(c_V)\subseteq\Qbar(\pi,\log2,G)$.
\end{lemma}

\begin{proof}
We have to show that the integral of every word of length at most two along every path from $-1$ to $i$ in $X(\C)$ lies in $\Qbar(\pi,\log2,G)$. Every such path is homotopic to $\sigma$ preceded by a product of the loops $\ell_0^{\pm1}$ and $\ell_1^{\pm1}$. By \eqref{eq:comp} the integral along such a path is a polynomial with rational coefficients in the integrals of words of length at most two along $\sigma$ and along the loops, and by Lemma~\ref{lem:loops} it is enough to treat $\sigma$. Along $\sigma$,
\[
  \int_\sigma\omega_0=\log i-\log(-1)=-\frac{i\pi}{2},\qquad
  \int_\sigma\omega_1=\log2-\log(1-i)=\tfrac12\log2+\frac{i\pi}{4},
\]
and, since $d\Li_2(t)=-\log(1-t)\,dt/t$ on the unit disk and $\Li_2(-1)=-\pi^2/12$,
\[
  \int_\sigma\omega_1\omega_0=\int_\sigma\bigl(\log2-\log(1-t)\bigr)\frac{dt}{t}=-\frac{i\pi}{2}\log2+\Li_2(i)+\frac{\pi^2}{12}.
\]
The words $\omega_0\omega_0$ and $\omega_1\omega_1$ give half the squares of the first two integrals, and $\omega_0\omega_1$ is given by the shuffle relation. By \eqref{eq:li2i} all these numbers lie in $\Qbar(\pi,\log2,G)$.
\end{proof}

\subsection{Presentation}\label{sec:presentation}

\begin{proposition}\label{prop:pres}
The motive $V$, with its Betti, de Rham and $2$-adic realizations, is a compatibly presented system over $F$, and its $2$-adic realization respects the motivic tensor structure and morphisms. The same holds after base change to every number field $k\supseteq F$.
\end{proposition}

\begin{proof}
Let $X_2=X\times X$ and let $\Delta\subset X_2$ be the union of the three curves $t_1=i$, $t_1=t_2$ and $t_2=-1$. By Deligne and Goncharov, after Beilinson \cite[3.3, Proposition 3.4, 3.12, 3.13]{DG}, $V$ is obtained from an object of $\mathrm{DM}(F)$ given by a finite complex built from the motives of the smooth schemes $X^m$, $m\le2$, whose cohomology in the Betti, de Rham and $\ell$-adic settings is the relative cohomology $H^2(X_2,\Delta)$ \cite[(3.3.2)]{DG}. By Proposition~\ref{prop:real}(2), $\omega_B(V)$ and the $2$-adic realization of $V$ are the singular and \'etale cohomology of the pair $(X_2,\Delta)$, the latter with its Galois action, and they correspond under the comparison isomorphism. By Proposition~\ref{prop:susp} of Appendix~C,
\[
  H^2(X_2,\Delta)(-3)\cong\theta H^5(Z)
\]
for a smooth affine variety $Z$ over $F$ and an idempotent $\theta$ built from pullbacks by algebraic maps, compatibly with the three realizations. So $V$ is a direct summand of a Tate twist of the cohomology of a smooth affine variety, a compatibly presented system. The $2$-adic realization of $\MT(F)$ is an exact tensor functor, compatible with comparison (Proposition~\ref{prop:real}(1)), which gives the second assertion. All these constructions commute with base change to a number field $k\supseteq F$.
\end{proof}

The construction follows \cite[Section ``Realizing paths in smooth affine cohomology'']{OddZ}, where it is carried out over $\Q$ for paths of every length; Ryan \cite[Section on presenting path motives]{Ryan} uses it for the projective line minus $0$, $\infty$ and the $N$-th roots of unity. We need only paths of length two over $\Q(i)$, and we give the suspension step with a complete proof in Appendix~C.

\subsection{Detection of extensions by the \texorpdfstring{$2$}{2}-adic realization}\label{sec:inj}

\begin{lemma}[after {\cite[Lemma ``Injectivity on extensions'']{OddZ}}]\label{lem:inj}
Let $F_0=\Q(i)$ and $n\ge2$. The $2$-adic realization map
\[
  \Ext^1_{\MT(F_0)}(\Q(0),\Q(n))\otimes_{\Q}\Q_2\longrightarrow H^1(F_0,\Q_2(n))
\]
is injective.
\end{lemma}

\begin{proof}
Let $A=H^1_{\rm mot}(F_0,\Z(n))$, so that $\Ext^1_{\MT(F_0)}(\Q(0),\Q(n))=A\otimes\Q$ \cite[\S\S1.1, 1.6]{DG}. We have to show that $A\otimes\Q_2\to H^1(F_0,\Q_2(n))$ is injective. We use two facts, both cited after \cite{OddZ}. First, $A$ is finitely generated: it is a subquotient of $K_{2n-1}(F_0)$ by the spectral sequence of Friedlander and Suslin \cite[Theorem 13.6]{FS}, and $K_{2n-1}(F_0)$ is finitely generated by Quillen's theorem. Second, for every $a\ge1$ the coefficient sequence and the Beilinson--Lichtenbaum comparison \cite[Theorems 6.16 and 6.17]{Voev} give an injection
\begin{equation}\label{eq:injmod}
  A/2^aA\hookrightarrow H^1(F_0,\Z/2^a(n)).
\end{equation}
By Proposition~\ref{prop:real}(3), the $2$-adic realization of the class of $c\in A$ lifts to $H^1(F_0,\Z_2(n))$ and reduces modulo $2^a$ to the image of $c$ under \eqref{eq:injmod}. So the realization map on $A$ is the inverse limit over $a$ of these injections. Since $A$ is finitely generated, $A\otimes\Z_2=\varprojlim_aA/2^aA$, and $H^1(F_0,\Z_2(n))=\varprojlim_aH^1(F_0,\Z/2^a(n))$ for continuous cohomology with finite coefficients. An inverse limit of injections is injective, so $A\otimes\Z_2\to H^1(F_0,\Z_2(n))$ is injective, and so is its tensor product with $\Q_2$.
\end{proof}

\subsection{Extension classes}\label{sec:classes}
By \cite[\S\S1.6--1.7]{DG}, $\Ext^1_{\MT(\mathcal{O})}(\Q(0),\Q(1))=\mathcal{O}^\times\otimes\Q$, of dimension one and spanned by the class of $1+i$ (the units of $\mathcal{O}$ are $i^a(1+i)^b$, and $(1+i)^2=2i$), and $\Ext^1_{\MT(\mathcal{O})}(\Q(0),\Q(2))=K_3(F)\otimes\Q$, of dimension $r_2(F)=1$ by Borel's theorem; these groups are the same in $\MT(F)$ for $n=2$, and $\Ext^2$ vanishes.

\begin{lemma}\label{lem:classes}
The class of $1+i$ in $\mathcal{O}^\times\otimes\Q$ is nonzero.
\end{lemma}

\begin{proof}
$1+i$ has absolute value $\sqrt2$, so it is not a root of unity.
\end{proof}

The next lemma gives the nonzero class in weight two. We follow \cite[Lemmas 2--3 and Section 5]{Twin}, where the same subquotient is constructed for paths from $-1$ to $i$ of every length. Let $V^\vee$ be the dual of $V$, the motive of paths from $-1$ to $i$ modulo the third power of the augmentation ideal. Its realization $\omega(V^\vee)$ is the algebra
\[
  A=\Q\langle e_0,e_1\rangle/(\text{words of length}\ge3),
\]
with $e_j$ dual to $\omega_j$ and the word $e_ae_b$ in degree $2$; a path $\gamma$ from $-1$ to $i$ has comparison image
\begin{equation}\label{eq:compA}
  \operatorname{comp}(\gamma)=1+\sum_a\Bigl(\int_\gamma\omega_a\Bigr)e_a+\sum_{a,b}\Bigl(\int_\gamma\omega_b\omega_a\Bigr)e_ae_b ,
\end{equation}
where in $\int_\gamma\omega_b\omega_a$ the form $\omega_b$ is integrated first, and by \eqref{eq:comp}, $\operatorname{comp}(pq)=\operatorname{comp}(p)\operatorname{comp}(q)$ when $q$ is traversed first. Let $J\subset A$ be the two-sided ideal generated by $e_1$; it is spanned by $e_1$, $e_0e_1$, $e_1e_0$ and $e_1e_1$, and $J^2=\Q e_1e_1$.

\begin{lemma}\label{lem:E}
There is a subquotient $E$ of $V^\vee$ in $\MT(\mathcal O)$, an extension of $\Q(0)$ by $\Q(2)$, with rational Betti and algebraic de Rham bases in which its comparison matrix is
\[
  \begin{pmatrix}1&0\\ \delta&c\,(2\pi i)^2\end{pmatrix},\qquad \delta=\Li_2(i)-\Li_2(-1)=\frac{\pi^2}{16}+iG,\quad c\in\Q^\times .
\]
The extension $E$ does not split, and the part of degree $-2$ of $\Lie U$ acts on $\omega(E)$ by a nonzero map.
\end{lemma}

\begin{proof}
We first describe the action of $U$ on $A$, then find the subquotient, then compute its periods, and finally show that it does not split.

For a point $z$ of $X(F)$ let $p_z$ be the canonical de Rham path from the tangential base point $1_0$ to $z$, which trivializes the torsor of paths in the realization $\omega$ \cite[6.2]{DG}. For $u$ in $U$ write $u(p_z)=p_z\,r_z(u)$, with $r_z(u)$ in the group $\Pi$ of \cite[5.8]{DG} for $N=1$, and let $u_0$ be the action of $u$ on $\Pi$, the fundamental group at $1_0$. Identifying the torsor of paths from $-1$ to $i$ with $\Pi$ by $p\mapsto p_i^{-1}pp_{-1}$, the element $u$ acts by
\begin{equation}\label{eq:uact}
  g\longmapsto r_i(u)\,u_0(g)\,r_{-1}(u)^{-1},
\end{equation}
and on $A$, whose group-like elements span it, by the same formula. Two facts about \eqref{eq:uact} are needed. First, $u_0(e_0)=e_0$ and $u_0(e_1)\in e_1+J^2$: the group $U$ maps into $D^1V$ \cite[Proposition 6.6]{DG}, and an element $a\in D^1$, which satisfies $a\equiv1$ modulo $J$, acts on $\Pi$ by fixing $e_0$ and conjugating $e_1$ by $a^{-1}$ \cite[(5.11.1)--(5.11.4)]{DG}. Second, $r_z(u)\equiv1$ modulo $J$ for $z\in\{-1,i\}$: the inclusion of $X$ in $\Gm$ maps the torsor of paths from $1_0$ to $z$ to the torsor of paths on $\Gm$, a torsor under the fundamental group $\Q(1)$ of $\Gm$ whose class in $\Ext^1(\Q(0),\Q(1))=\mathcal O^\times\otimes\Q$ is the class of $z$ \cite[Section ``Ordinary and tangential endpoints'']{OddZ}; since $z$ is a root of unity this class is zero, so $U$ acts trivially on that torsor, as in the proof of \cite[Proposition 6.6]{DG}, and $r_z(u)$ lies in the kernel $D^1$ of the map from $\Pi$ to the fundamental group of $\Gm$.

Let $W\subset A$ be the span of $1$, $J$ and $e_0e_0$, the elements with zero coordinate on $e_0$, and $S\subset W$ the span of $e_1$, $e_1e_0$, $e_1e_1$ and $e_0e_0$. We show that $W$ and $S$ are stable under $U$. By the two facts, $u(1)=r_ir_{-1}^{-1}\in1+J$, and $u(e_0e_0)=e_0e_0$, since the other terms of $r_ie_0e_0r_{-1}^{-1}$ have length at least three. The ideal $J$ is stable, and for $w\in J$ we have $u(w)\equiv u_0(w)\equiv w$ modulo $J^2$; so $U$ acts trivially on $J/J^2$, and every subspace of $J$ containing $J^2$ is stable. Hence $W$ and $S$ are stable. Both are spanned by words, hence graded, so they are subobjects of $V^\vee$ \cite[Proposition 2.2(ii)]{DG}, and $E=W/S$ has the basis formed by the images of $1$, in degree $0$, and of $e_0e_1$, in degree $2$. It is an extension of $\Q(0)$ by $\Q(2)$.

For the periods, let $\sigma$ and $\ell_0$ be as in Section~\ref{sec:periods} and $\Gamma=\frac34\,\sigma+\frac14\,\sigma\ell_0$, a rational combination of paths from $-1$ to $i$, so an element of the Betti realization of $V^\vee$. By \eqref{eq:compA} and the proof of Lemma~\ref{lem:field}, the coordinates of $\operatorname{comp}(\Gamma)$ on $1$ and $e_0$ are $1$ and
\[
  \tfrac34\Bigl(-\frac{i\pi}{2}\Bigr)+\tfrac14\Bigl(-\frac{i\pi}{2}+2\pi i\Bigr)=0 ,
\]
so $\operatorname{comp}(\Gamma)$ lies in $W\otimes\C$, and $\Gamma$ lies in the Betti realization of $W$. By \eqref{eq:comp} and Lemma~\ref{lem:loops}, $\int_{\sigma\ell_0}\omega_1\omega_0=\int_\sigma\omega_1\omega_0+2\pi i\log2$, so the coordinate of $\operatorname{comp}(\Gamma)$ on $e_0e_1$ is, by the proof of Lemma~\ref{lem:field} and \eqref{eq:li2i},
\[
  \int_\sigma\omega_1\omega_0+\frac{\pi i}{2}\log2=\Li_2(i)+\frac{\pi^2}{12}=\Li_2(i)-\Li_2(-1)=\frac{\pi^2}{16}+iG .
\]
The image of $\Gamma$ in $E$ and a generator of the Betti realization of the subobject $\Q(2)$, whose comparison image is a nonzero rational multiple of $(2\pi i)^2$ times the image of $e_0e_1$, give the matrix of the statement.

Suppose $E$ splits. A subobject of $E$ mapping isomorphically to $\Q(0)$ has its realization $\omega$ in degree $0$, spanned by the image of $1$, and its Betti realization contains a vector $q\Gamma+rt$ with $q\in\Q^\times$, $r\in\Q$ and $t$ the Betti generator of $\Q(2)$. Its comparison image $q+(q\delta+rc(2\pi i)^2)e_0e_1$ would be a multiple of the image of $1$, so $\delta=-(r/q)\,c\,(2\pi i)^2$ would be real. But $\operatorname{Im}\delta=G\ne0$. So $E$ does not split, its class in $\Ext^1(\Q(0),\Q(2))$ is nonzero, and the part of degree $-2$ of $\Lie U$, which acts on $\omega(E)$ through its pairing with this class \cite[(2.8.2)]{DG}, acts by a nonzero map.
\end{proof}

\begin{remark}\label{rem:bloch}
By Suslin's theorem the group $K_3(F)\otimes\Q$ is the Bloch group of $F$ tensored with $\Q$, and under this identification the Borel regulator is given by the Bloch--Wigner dilogarithm $D(z)=\operatorname{Im}\Li_2(z)+\arg(1-z)\log|z|$ at the complex embeddings \cite[Section 1]{Gon}, \cite[Chapter I, Section 5]{Zag}. Here $D(i)=G$ and $D(-1)=0$, which suggests that the class of $E$ is a nonzero multiple of the class of $[i]-[-1]$. We do not use this identification.
\end{remark}

\subsection{The motivic group of $V$}
Let $H$ be the image in $\mathrm{GL}(\omega(V))$ of the motivic Galois group of $\MT(\mathcal{O})$ for the fiber functor $\omega=\bigoplus_n\omega_n$ of \cite[1.1]{DG}, $\omega_n(M)=\operatorname{Hom}(\Q(n),\mathrm{gr}^W_{-2n}M)$,, and $U\subset H$ the image of its unipotent radical. The grading of $\omega$ by weight gives a cocharacter $\Gm\to H$, and $H=\Gm\ltimes U$ because $V$ contains Tate objects of different weights. The Lie algebra of the motivic unipotent group of $\MT(\mathcal{O})$ is a free graded Lie algebra with one generator in degree $-n$ for each element of a basis of $\Ext^1_{\MT(\mathcal{O})}(\Q(0),\Q(n))^\vee$ \cite[\S\S1.6, 2.3]{DG}; by the dimensions above it has one generator $\epsilon_1$ in degree $-1$ (dual to the class of $1+i$) and one generator $\epsilon_2$ in degree $-2$.

\begin{lemma}\label{lem:H}
$\operatorname{Lie}U$ is spanned by the images $e_1,e_2$ of $\epsilon_1,\epsilon_2$, both nonzero; in particular $U$ is abelian and $\dim H=3$.
\end{lemma}

\begin{proof}
We show first that $\operatorname{Lie}U$ is spanned by $e_1,e_2$ and is abelian, and then that $e_1\ne0$ and $e_2\ne0$.

An element of degree $-k$ lowers the weight by $2k$, and the weights of $V$ lie in $\{0,2,4\}$, so elements of degree $\le-3$ act by zero. In degree $-2$ the free Lie algebra is spanned by $\epsilon_2$ and $[\epsilon_1,\epsilon_1]=0$. Hence $\operatorname{Lie}U$ is spanned by $e_1$ and $e_2$, and $[e_1,e_2]$, of degree $-3$, is zero.

The subobject $W_2V$ of functions of length at most one contains the constants $\Q(0)$, with quotient $\Q(-1)^2$ spanned by the classes of $\omega_0$ and $\omega_1$. Its two extension classes in $\Ext^1(\Q(-1),\Q(0))=\Ext^1(\Q(0),\Q(1))=\mathcal{O}^\times\otimes\Q$ are those of
\[
  -i=\frac{i}{-1}\qquad\text{and}\qquad 1+i=\frac{1-(-1)}{1-i},
\]
read off from $\int_\sigma\omega_0=\log(-i)$ and $\int_\sigma\omega_1=\log(1+i)$, and the second is nonzero by Lemma~\ref{lem:classes}. So $e_1\ne0$.

By Lemma~\ref{lem:E}, the part of degree $-2$ of $\Lie U$ acts by a nonzero map on a subquotient of $V^\vee$, hence on $V$. On $V$ this part is spanned by $e_2$, so $e_2\ne0$, and $\dim U=2$, $\dim H=3$.
\end{proof}

\paragraph{Betti coordinates.} Theorem~\ref{thmA} refers to Betti coordinates. Let $H_B$ be the group of tensor automorphisms of the Betti fiber functor $\omega_B$ of Section~\ref{sec:realization}, with $F_0=F$, on the Tannakian subcategory of $\MT(\mathcal O)$ generated by $V$, and $U_B\subseteq H_B$ the kernel of the action on the graded pieces of the weight filtration. The Lie algebras of $H$ and $U$ are images of subobjects of the motive $\operatorname{End}(V)$ \cite[2.8(b)]{DG}, so $\Lie U_B=\omega_B(\Lie U)$. By Lemma~\ref{lem:H}, $\Lie U$ is the sum of a copy of $\Q(1)$ spanned by $e_1$ and a copy of $\Q(2)$ spanned by $e_2$. Hence $U_B$ is abelian of dimension $2$, $\Lie U_B$ is the sum of two lines $L_1$, $L_2$, and $H_B/U_B=\Gm$ acts on $L_n$ by $t^{-n}$. Since $\Gm$ is linearly reductive and $U_B$ is unipotent, $H_B\to\Gm$ has a section; we fix one, so that $H_B=\Gm\ltimes U_B$, and we choose generators $e_1$ of $L_1$ and $e_2$ of $L_2$. As in the de Rham coordinates, $e_n$ lowers the weight by $2n$, and $\dim H_B=3$.

\subsection{Density of the dyadic Galois image}\label{sec:density}
Let $\rho$ be the action of $\operatorname{Gal}(\Qbar/F)$ on $\omega_B(V)\otimes\Q_2$ through the $2$-adic realization and the comparison isomorphism of Proposition~\ref{prop:real}(1), and let $\Gamma$ be the Zariski closure of its image. By Propositions~\ref{prop:pres} and~\ref{prop:real}(1), $\operatorname{Gal}(\Qbar/F)$ acts by tensor automorphisms of $\omega_B\otimes\Q_2$ on the Tannakian subcategory generated by $V$, so $\Gamma\subseteq H_{B,\Q_2}$.

\begin{proposition}\label{prop:dense}
The identity component of $\Gamma$ is $\Gamma^\circ=H_{B,\Q_2}$. In particular the group $G_V$ of Theorem~\ref{thmA} has dimension $3$.
\end{proposition}

We follow \cite[Proposition on density]{OddZ}. In the Betti coordinates fixed after Lemma~\ref{lem:H}, $H_B=\Gm\ltimes U_B$ with $U_{B,\Q_2}=\Q_2e_1\oplus\Q_2e_2$, and $t\in\Gm$ acts on $e_1$ by $t^{-1}$ and on $e_2$ by $t^{-2}$. Let $\Gamma^\circ$ be the identity component of $\Gamma$ and
\begin{equation}\label{eq:N}
  N=\Gamma^\circ\cap U_{B,\Q_2}.
\end{equation}
Since $\Gamma^\circ$ has finite index in $\Gamma$, we have $\rho^{-1}(\Gamma^\circ(\Q_2))=\operatorname{Gal}(\Qbar/F')$ for a finite extension $F'$ of $F$. For $j=1,2$ let
\begin{equation}\label{eq:pj}
  p_j:H_{B,\Q_2}\longrightarrow H_{B,\Q_2}/\exp(\Q_2e_{3-j})\cong\Gm\ltimes\Q_2e_j
\end{equation}
be the quotient map; $p_1$ is the action of $H_B$ on $W_2V$, on which $e_2$ acts by zero. Write $p_j(\rho(\gamma))=(\chi(\gamma),u_j(\gamma))$ with $\chi(\gamma)$ the image of $\rho(\gamma)$ in $H_B/U_B=\Gm$, a power of the cyclotomic character, and $u_j(\gamma)\in\Q_2e_j$; then $u_j$ is a continuous $1$-cocycle with values in $\Q_2e_j$, which we call the component along $e_j$ of $p_j\circ\rho$.

\begin{lemma}\label{lem:split}
Let $n\ne0$ be an integer and let $\Gm$ act on $\mathbb{G}_a$ over $\Q_2$ by $t\cdot u=t^nu$. Let $T\subseteq\Gm\ltimes\mathbb{G}_a$ be a closed connected subgroup that maps onto $\Gm$ and meets $\mathbb{G}_a$ only in the identity. Then $T=(1,a)\,\Gm\,(1,a)^{-1}$ for some $a\in\Q_2$.
\end{lemma}

\begin{proof}
The projection $T\to\Gm$ is bijective, hence an isomorphism in characteristic $0$, so $T=\{(t,c(t))\}$ for a regular function $c$ on $\Gm$. Since $(t,u)(s,v)=(ts,u+t^nv)$ and $T$ is a subgroup, $c(ts)=c(t)+t^nc(s)=c(s)+s^nc(t)$, hence
\[
  c(t)(1-s^n)=c(s)(1-t^n)\qquad\text{for all }t,s.
\]
Fixing $s$ with $s^n\ne1$ gives $c(t)=a(1-t^n)$ with $a=c(s)/(1-s^n)$, and $(1,a)(t,0)(1,a)^{-1}=(t,a-t^na)=(t,c(t))$.
\end{proof}

\begin{lemma}\label{lem:Nlist}
$\Gamma^\circ$ maps onto $\Gm$, and $N$ is one of $0$, $\Q_2e_1$, $\Q_2e_2$, $U_{B,\Q_2}$.
\end{lemma}

\begin{proof}
The image of $\Gamma$ in $\Gm$ is the Zariski closure of the image of the cyclotomic character, which is infinite. The proper closed subgroups of $\Gm$ are finite, so $\Gamma$ maps onto $\Gm$, and so does $\Gamma^\circ$, whose image is closed and of finite index. The group $N$ is a closed subgroup of a vector group in characteristic $0$, hence a linear subspace. It is normal in $\Gamma^\circ$, and $(t,u)\in H_B$ acts on the abelian group $U_B$ through $t$ only, so $N$ is stable under $\Gm$. It is therefore a sum of eigenspaces, and the characters $t^{-1}$ and $t^{-2}$ are distinct.
\end{proof}

\begin{lemma}\label{lem:cobound}
Let $j\in\{1,2\}$ and suppose $N\subseteq\Q_2e_{3-j}$. Then the component along $e_j$ of the cocycle $p_j\circ\rho$, restricted to $\operatorname{Gal}(\Qbar/F')$, is a coboundary.
\end{lemma}

\begin{proof}
Let $T=p_j(\Gamma^\circ)$. We show that $T$ satisfies the hypotheses of Lemma~\ref{lem:split}. It maps onto $\Gm$ by Lemma~\ref{lem:Nlist}. If $h\in \Gamma^\circ$ and $p_j(h)\in\Q_2e_j$, then $h\in U_B$, so $h\in N\subseteq\Q_2e_{3-j}=\ker p_j$ and $p_j(h)=1$. By Lemma~\ref{lem:split}, $T=(1,a)\Gm(1,a)^{-1}$ for some $a\in\Q_2$. Since $\rho(\operatorname{Gal}(\Qbar/F'))\subseteq \Gamma^\circ(\Q_2)$, the component along $e_j$ of $p_j\circ\rho$ on $\operatorname{Gal}(\Qbar/F')$ is the coboundary of $a$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dense}]
By Lemma~\ref{lem:Nlist} it is enough to exclude $N\subseteq\Q_2e_2$ and $N\subseteq\Q_2e_1$: then $N=U_{B,\Q_2}$, and $\Gamma^\circ$, which maps onto $\Gm$, is $H_{B,\Q_2}$, of dimension $3$.

Suppose $N\subseteq\Q_2e_2$. By Lemma~\ref{lem:cobound} with $j=1$, the extension class of $W_2V\otimes\Q_2$ restricted to $\operatorname{Gal}(\Qbar/F')$ vanishes. By Proposition~\ref{prop:real}(3) with $n=1$, its components are the Kummer classes of $-i$ and $1+i$, so
\[
  \kappa(1+i)=0\quad\text{in }H^1(F',\Q_2(1)),
\]
where $\kappa:F'^\times\otimes\Q_2\to H^1(F',\Q_2(1))$ is the Kummer map. But $\kappa$ is injective and $1+i$ is not a root of unity (Lemma~\ref{lem:classes}).

Suppose $N\subseteq\Q_2e_1$. By Lemma~\ref{lem:cobound} with $j=2$, the component along $e_2$ vanishes on $\operatorname{Gal}(\Qbar/F')$. The projection of $\Lie U$ onto its part of degree $-2$ gives the action on extensions of $\Q(0)$ by $\Q(2)$ \cite[(2.8.2)]{DG}, so this component, multiplied by the nonzero pairing of $e_2$ with the class $c\in\Ext^1(\Q(0),\Q(2))$ of the extension $E$ of Lemma~\ref{lem:E}, is a cocycle whose class is the $2$-adic realization of $c$ (Proposition~\ref{prop:real}(1)). With $r$ the realization map of Lemma~\ref{lem:inj} for $n=2$,
\[
  \operatorname{res}_{F'/F}\,r(c)=0\quad\text{in }H^1(F',\Q_2(2)).
\]
Since $\operatorname{cor}\circ\operatorname{res}$ is multiplication by $[F':F]$ on $H^1(F,\Q_2(2))$, we get $r(c)=0$. But $r$ is injective (Lemma~\ref{lem:inj}) and $c\ne0$ (Lemma~\ref{lem:E}).
\end{proof}

\subsection{Independence of \texorpdfstring{$\pi$, $\log2$ and $G$}{pi, log 2 and G}}\label{sec:direct}

\begin{proposition}\label{prop:direct}
Assume Theorem~\ref{thmA}. Then $\pi$, $\log2$ and $G$ are algebraically independent over $\Qbar$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:direct}]
By Proposition~\ref{prop:pres}, $V$ is a compatibly presented system at the number field point $i$ of $X$ over $F$. By Theorem~\ref{thmA} and Proposition~\ref{prop:dense}, $\trdeg_{\Qbar}\Qbar(c_V)\ge3$. By Lemma~\ref{lem:field}, $\trdeg_{\Qbar}\Qbar(\pi,\log2,G)\ge\trdeg_{\Qbar}\Qbar(c_V)\ge3$. A field generated over $\Qbar$ by three elements has transcendence degree at most three, with equality exactly when the three elements are algebraically independent.
\end{proof}

\section{Periods of \texorpdfstring{$1$}{1}-motives}\label{sec:onemot}

\begin{proposition}\label{prop:h3a}
For every finite sum $M$ of $1$-motives over a number field containing $\sqrt{-1}$, $M$ with its Betti, de Rham and $2$-adic realizations is a compatibly presented system.
\end{proposition}

\begin{proof}
Let $M$ be a finite sum of $1$-motives over a number field $k$. We have to show that the realizations of $M$ are obtained from the cohomology of smooth varieties relative to smooth divisors by direct sums and subquotients, through maps compatible with the Betti, de Rham and $2$-adic realizations.

Ayoub and Barbieri-Viale \cite[Theorem 5.6]{ABV} identify the $1$-motives over $k$ with Nori's diagram category of the pairs $(C,Z)$, where $C$ is a smooth affine curve over $k$ and $Z$ a finite set of closed points of $C$, represented by the first relative homology. In the contravariant form of Huber and W\"ustholz \cite[Theorem A.7, Section 13.2]{HW}, every object of this category is a subquotient of
\begin{equation}\label{eq:H1sum}
  \bigoplus_{j=1}^rH^1(C_j,Z_j)
\end{equation}
for finitely many such pairs.

Nori's universal property gives an exact faithful functor from these motives to mixed realizations: the Betti realization with its mixed Hodge structure, the de Rham realization and the $\ell$-adic realizations with their Galois actions, with the comparison isomorphisms \cite[\S6.2 and \S6.6]{ABV}. On the pairs $(C,Z)$ it agrees with the realization of the $1$-motive of the pair \cite[Lemma 6.7]{ABV}, after Deligne \cite[\S10.3]{DeligneIII}. So the realizations of $M$ are subquotients of those of \eqref{eq:H1sum}, compatibly with comparison, and each $H^1(C_j,Z_j)$ is the cohomology of a smooth affine curve relative to a smooth divisor.

The construction gives the cohomological realization of $M$, the dual of the homological one. The two comparison matrices are inverse transposes of each other, so the field generated by the periods and the dimension of the Galois image are the same.
\end{proof}

\begin{lemma}\label{lem:mtg}
Let $M$ be a $1$-motive over a number field $k$ for which the Mumford--Tate conjecture holds at $2$, in the sense of Theorem~\ref{thm:jossen}. Then $G_M=\MT(M)_{\Q_2}$.
\end{lemma}

\begin{proof}
Let $\Gamma$ be the $2$-adic Galois image of $M$ and $U\subseteq\Gamma$ an open subgroup contained in $\MT(M)(\Q_2)$ and open in it. Since $\Gamma$ is compact, $U$ has finite index in $\Gamma$, so the Zariski closures of $U$ and of $\Gamma$ have the same identity component $G_M$. The Zariski closure of $U$ lies in $\MT(M)_{\Q_2}$, so $G_M\subseteq\MT(M)_{\Q_2}$. The Lie algebra of the $2$-adic Lie group $U$ is contained in that of its Zariski closure, and equals $\Lie\MT(M)\otimes\Q_2$ because $U$ is open in $\MT(M)(\Q_2)$. So $\dim G_M\ge\dim\MT(M)$, and since $\MT(M)$ is connected, $G_M=\MT(M)_{\Q_2}$.
\end{proof}

\begin{proposition}\label{prop:h3b}
Assume Theorem~\ref{thmC}. Let $M$ be a finite sum of $1$-motives over a number field $k$. Then $G_M=\MT(M)_{\Q_2}$, and $\trdeg_{\Qbar}\Qbar(c_M)\le\dim G_M$.
\end{proposition}

\begin{proof}
A finite sum of $1$-motives is a $1$-motive. Let $B=\mathrm{gr}^W_{-1}M$, an abelian variety over $k$. We show first that the Mumford--Tate conjecture holds for $B$ at $2$. If $B=0$ there is nothing to show. Otherwise, let $\Gamma_B$ be the $2$-adic Galois image of $B$ and $\overline\Gamma_B$ its Zariski closure. By Theorem~\ref{thm:bogomolov}, $\Gamma_B$ is open in $\overline\Gamma_B(\Q_2)$. The group $U=\Gamma_B\cap\overline\Gamma_B^{\,\circ}(\Q_2)$ is open in $\Gamma_B$, and open in $\overline\Gamma_B^{\,\circ}(\Q_2)$, which is $\MT(B)(\Q_2)$ by Theorem~\ref{thmC} with $\ell=2$.

By Theorem~\ref{thm:jossen}, the Mumford--Tate conjecture then holds for $M$ at $2$, and Lemma~\ref{lem:mtg} gives $G_M=\MT(M)_{\Q_2}$.

For the inequality, André \cite[2.1]{AndreConj}, as stated by Bertolin \cite[p.~205]{Bertolin}, gives $\trdeg_{\Q}K(c_M)\le\dim\MT(M)+\trdeg_{\Q}K$ for a $1$-motive $M$ over a subfield $K$ of $\C$. For $K=\Qbar$ this reads $\trdeg_{\Qbar}\Qbar(c_M)\le\dim\MT(M)=\dim G_M$.
\end{proof}

\begin{remark}\label{rem:h3a}
For Theorem~\ref{thm:abv} and Proposition~\ref{prop:h3a} we read \cite[Sections 5 and 6]{ABV} and \cite[Theorem A.7 and Section 13.2]{HW}. In Deligne \cite[\S10.3]{DeligneIII}, which \cite{ABV} cite for the comparison on curves, we read the definition of the motivic $H^1$ of a curve \cite[(10.3.4)]{DeligneIII} and the statements of its $\ell$-adic and Hodge comparisons \cite[(10.3.6)--(10.3.8)]{DeligneIII}, not their proofs. We have not read Andr\'e's preprint \cite{AndreConj}, which we cite after \cite{Bertolin}.
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proofmain}

By Lemma~\ref{lem:H} and Proposition~\ref{prop:dense}, the Lie algebra of $G_V$ is spanned by the image of the weight cocharacter and the two nonzero elements $e_1$, $e_2$, where $e_1$ lowers the weight by $2$ and $e_2$ lowers it by $4$; the proof applies to every finite extension $k$ of $F$.

\begin{lemma}\label{lem:proj}
Let $M$ be a finite sum of $1$-motives over a number field $k\supseteq F$, and $S=M\oplus V$ over $k$. Then $G_S\subseteq G_M\times G_V$, and the projections $p_M:G_S\to G_M$ and $p_V:G_S\to G_V$ and their differentials are surjective.
\end{lemma}

\begin{proof}
The Galois group acts on the $2$-adic realization of $S$ block-diagonally, so $G_S\subseteq G_M\times G_V$. The image of $G_S$ in $\mathrm{GL}(M_{\Q_2})$ is a closed connected subgroup, since the image of an algebraic group under a morphism is closed; it contains a subgroup of finite index of the Galois image on $M$, hence contains $G_M$, and it is contained in $G_M$. So $p_M$ is surjective, and likewise $p_V$. In characteristic $0$ a surjective morphism of algebraic groups has a surjective differential.
\end{proof}

Fix $M$, $k$ and $S=M\oplus V$ as in Lemma~\ref{lem:proj}, and let $\rho_S$ be the action of $\operatorname{Gal}(\Qbar/k)$ on $S_{\Q_2}$. The $1$-motive $M$ extends to a $1$-motive over the ring of $\Sigma$-integers of $k$ for a finite set $\Sigma$ of primes, so its $2$-adic realization is unramified outside $\Sigma$ and the primes above $2$; $V$ is mixed Tate over $\Z[i,\frac12]$, so its realization is unramified outside $2$. Choose a prime $\mathfrak p$ of $k$ outside $\Sigma$ and not above $2$, with residue field of order $q$, and $m\ge1$ such that
\begin{equation}\label{eq:frob}
  f=\rho_S(\mathrm{Frob}_{\mathfrak p})^m\in G_S(\Q_2);
\end{equation}
such an $m$ exists because $G_S$ has finite index in the Zariski closure of the image of $\rho_S$. By Lemma~\ref{lem:proj}, $f=(f_M,f_V)$ with $f_M\in G_M(\Q_2)$ and $f_V\in G_V(\Q_2)$. We use the arithmetic Frobenius; the other convention inverts all eigenvalues below.

\begin{lemma}\label{lem:frobM}
For every embedding of $\overline{\Q}_2$ in $\C$, the eigenvalues of $\Ad(f_M)$ on $\gl(M_{\Q_2})$ have absolute values in $\{q^{am}:a\in\{-1,-\tfrac12,0,\tfrac12,1\}\}$.
\end{lemma}

\begin{proof}
The eigenvalues of $\Ad(f_M)$ are quotients of eigenvalues of $f_M$, so it is enough to show that those have absolute values in $\{1,q^{m/2},q^m\}$. The weight filtration of the $2$-adic realization of a $1$-motive has graded pieces coming from the lattice, the abelian variety and the torus \cite[\S10]{DeligneIII}. Frobenius acts on the first with roots of unity as eigenvalues, on the second with Weil numbers of absolute value $q^{1/2}$, and on the third with $q$ times roots of unity.
\end{proof}

\begin{lemma}\label{lem:frobV}
With $f_V$ as in \eqref{eq:frob}, $\Ad(f_V)e_2=q^{2m}e_2$, with $e_2\in\Lie G_V$ as in the Betti coordinates fixed after Lemma~\ref{lem:H}.
\end{lemma}

\begin{proof}
Frobenius acts on $\Q_2(-j)$ by $q^{-j}$, so $f_V$ acts on the graded pieces of weights $0$ and $4$ of $V$ by $1$ and $q^{-2m}$. Let $E\subseteq\gl(V_{\Q_2})$ be the space of endomorphisms that map $V$ into $W_0V$ and vanish on $W_2V$, so that
\[
  E\cong\operatorname{Hom}(\mathrm{gr}^W_4V,\mathrm{gr}^W_0V).
\]
Since $e_2$ lowers the weight by $4$, $e_2\in E$. Since $f_V$ preserves the weight filtration, $\Ad(f_V)$ preserves $E$ and acts on it by the scalar $1\cdot(q^{-2m})^{-1}=q^{2m}$.
\end{proof}

\begin{proposition}\label{prop:jump}
Let $M$ be a finite sum of $1$-motives over a number field $k\supseteq F$, and $S=M\oplus V$ over $k$. Then $\dim G_S\ge\dim G_M+1$.
\end{proposition}

\begin{proof}
Suppose $\dim G_S=\dim G_M$; we derive a contradiction. By Lemma~\ref{lem:proj}, $p_M$ is surjective with finite kernel, so $dp_M:\Lie G_S\to\Lie G_M$ is an isomorphism, and
\[
  \psi=dp_V\circ(dp_M)^{-1}:\Lie G_M\longrightarrow\Lie G_V
\]
is surjective. Let $f=(f_M,f_V)$ be as in \eqref{eq:frob}. The projections commute with conjugation, so
\[
  \psi\circ\Ad(f_M)=\Ad(f_V)\circ\psi .
\]
Hence $\Lie G_V\otimes\overline{\Q}_2$ is a quotient of $\Lie G_M\otimes\overline{\Q}_2$ as a module over the polynomial ring in $\Ad(f)$, and every eigenvalue of $\Ad(f_V)$ on $\Lie G_V$ is an eigenvalue of $\Ad(f_M)$ on $\Lie G_M\subseteq\gl(M_{\Q_2})$. By Lemma~\ref{lem:frobV}, $q^{2m}$ is an eigenvalue of $\Ad(f_V)$ on $\Lie G_V$, and by Lemma~\ref{lem:frobM} it is not an eigenvalue of $\Ad(f_M)$, since $q>1$.
\end{proof}

\begin{lemma}\label{lem:reduce}
Suppose $G$ is algebraic over $F_1$. Then there are a number field $k\supseteq F$ and a finite sum $M$ of $1$-motives over $k$ such that $\pi,\log2\in\Qbar(c_M)$ and $G$ is algebraic over $\Qbar(c_M)$.
\end{lemma}

\begin{proof}
A polynomial relation for $G$ over $F_1$ involves finitely many elements of $F_1$, each a rational function over $\Qbar$ in finitely many periods of finitely many $1$-motives. The periods of a finite direct sum of $1$-motives are the periods of its summands, so $G$ is algebraic over $\Qbar(c_{M_0})$ for a finite sum $M_0$ of $1$-motives over $\Qbar$. Let $M=M_0\oplus K$, where $K$ is the Kummer $1$-motive $[\Z\to\Gm,\ 1\mapsto 2]$, whose periods include $2\pi i$ and $\log2$, and let $k\supseteq F$ be a number field over which $M$ is defined.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose $G$ is algebraic over $F_1$, let $k$ and $M$ be as in Lemma~\ref{lem:reduce}, and put $S=M\oplus V$ over $k$. By Propositions~\ref{prop:pres} and~\ref{prop:h3a}, $S$ is a compatibly presented system, as a sum of such systems. By Lemma~\ref{lem:field}, and since $\pi,\log2\in\Qbar(c_M)$,
\[
  \Qbar(c_S)=\Qbar(c_M,c_V)\subseteq\Qbar(c_M,G),
\]
which is algebraic over $\Qbar(c_M)$. By Theorem~\ref{thmA}, Proposition~\ref{prop:jump} and Proposition~\ref{prop:h3b},
\[
  \trdeg_{\Qbar}\Qbar(c_M)=\trdeg_{\Qbar}\Qbar(c_S)\ge\dim G_S\ge\dim G_M+1\ge\trdeg_{\Qbar}\Qbar(c_M)+1,
\]
a contradiction, since $\trdeg_{\Qbar}\Qbar(c_M)$ is finite.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:main}]
The independence of $\pi$, $\log2$ and $G$ is Proposition~\ref{prop:direct}. Under Theorem~\ref{thmC} as well it also follows from Theorem~\ref{thm:main}: $\pi$ and $\log2$ are periods of the Kummer $1$-motive $[\Z\to\Gm,\ 1\mapsto2]$, so they lie in $F_1$, and Lemma~\ref{lem:tower} with $L=F_1$ applies. A relation $G=r\pi^2$ with $r$ rational, or $G\in\Qbar(\pi,\log2)$, would be an algebraic relation among them.
\end{proof}

\section{Non-critical Dirichlet \texorpdfstring{$L$}{L}-values}\label{sec:L}

This section proves Theorems~\ref{thm:LF1} and~\ref{thm:LQbar} and Corollary~\ref{cor:N4}. The argument is that of Sections~\ref{sec:V} and~\ref{sec:proofmain}, with the motive $V$ replaced by a motive $Q$ built from paths on the projective line minus $0$, $\infty$ and the $N$-th roots of unity. The periods of $Q$ are polylogarithms at roots of unity, which a finite Fourier transform expresses through powers of $\pi$ and Dirichlet $L$-values (Lemma~\ref{lem:span}). Its Galois image is abelian, with one dimension in weight $2n$ for each non-critical $L$-value $L(n,\psi)$ (Lemma~\ref{lem:HQ} and Proposition~\ref{prop:Qdense}). A Frobenius element then counts these dimensions against those of the Galois image of a $1$-motive (Proposition~\ref{prop:count}), as in Proposition~\ref{prop:jump}.

For $n\ge2$ and $N\ge1$ let $\Psi_{N,n}$ be the set of primitive Dirichlet characters $\psi$ whose conductor divides $N$ and which satisfy $\psi(-1)=(-1)^{n-1}$. The trivial character, of conductor $1$, belongs to $\Psi_{N,n}$ exactly when $n$ is odd, and then $L(n,\mathbf 1)=\zeta(n)$. For $n_0\ge2$ put
\begin{equation}\label{eq:Lambda}
  \Lambda_{N,n_0}=\bigl(L(n,\psi)\bigr)_{2\le n\le n_0,\ \psi\in\Psi_{N,n}},
\end{equation}
a finite family indexed by the pairs $(n,\psi)$, and fix $\zeta_N=e^{2\pi i/N}$.

\subsection{The depth-one motive}

Fix $N\ge1$ and let $k=\Q(\mu_N)$, with the embedding $\sigma:k\to\C$ that sends a chosen generator of $\mu_N(k)$ to $\zeta_N$. Let $X_N=\mathbb P^1\smallsetminus\{0,\mu_N,\infty\}$ over $k$, and let
\[
  P=P_{(-1)_1,1_0}
\]
be the motivic torsor of paths from the tangential base point $1_0$ at $0$ to the tangential base point $(-1)_1$ at $1$ \cite[\S\S4, 5.3]{DG}. Its affine ring $\cO(P)$ is an ind-object of $\MT(\cO_k[1/N])$ \cite[5.3]{DG}. In the realization $\omega$ the Lie algebra of $\pi_1(X_N,1_0)$ is the completed free Lie algebra $L^\wedge$ on generators $e_0$ and $e_\zeta$, $\zeta\in\mu_N(k)$ \cite[5.8]{DG}.

The inclusion of $X_N$ in $\mathbb A^1\smallsetminus\{0\}$ defines the depth filtration $D$ of $\pi_1(X_N,1_0)$: $D^1$ is the kernel of the map to the fundamental group of $\mathbb A^1\smallsetminus\{0\}$, and $D^{n+1}$ is the $n$-th term of the descending central series of $D^1$ \cite[6.1]{DG}. These filtrations are motivic, and the quotients $P/D^n$ form a quotient groupoid \cite[6.1]{DG}. In the realization $\omega$, $D^1L$ is the kernel of the map $L\to\Q e_0$ that kills the $e_\zeta$, and $D^1L/D^2L$ has as basis the images of the elements $(\operatorname{ad}e_0)^{n-1}(e_\zeta)$, $n\ge1$, $\zeta\in\mu_N(k)$ \cite[6.7]{DG}. We write $E_n$ for the span of those with fixed $n$; it has weight $-2n$.

\begin{definition}\label{def:Q}
For $n_0\ge1$, $Q=Q_{N,n_0}$ is the motive of functions of weight at most $2n_0$ on the quotient torsor $P/D^2$, that is, $Q=W_{2n_0}\cO(P/D^2)$, a subobject of $W_{2n_0}\cO(P)$ in $\MT(\cO_k[1/N])$.
\end{definition}

Functions on $P/D^2$ form a sub-ind-object of $\cO(P)$ \cite[6.1]{DG}, and $W_{2n_0}$ of it is finite-dimensional because $W_{2n_0}\cO(P)$ is \cite[5.8--5.9]{DG}.

Let $F_0=\Q(\mu_{\mathrm{lcm}(N,4)})$, which contains $k$ and $\sqrt{-1}$.

\begin{lemma}\label{lem:Qpres}
For every number field $k'\supseteq F_0$, the motive $Q\otimes_kk'$ with its Betti, de Rham and $2$-adic realizations is a compatibly presented system.
\end{lemma}

\begin{proof}
Ryan \cite[Proposition 3.1]{Ryan} shows that $V_L\otimes_kF_0$, where $V_L$ is the sum of $\Q(1)$ and the motives $W_{2L}\cO(P_{b,a})$ for $a,b$ in the set of tangential base points of \cite[5.3]{DG}, is a compatibly presented system in the sense of \cite[\S\S5.3, 8.1]{Mono}, following \cite[\S3]{OddZ}. For $L=n_0$ the motive $Q$ is a subobject of a summand of $V_L$. A compatibly presented system is a subquotient of a finite sum of tensor products of the basic systems whose defining subobjects correspond in the three realizations \cite[\S8.1]{Mono}; a subobject in $\MT(F_0)$ has this property, since the Hodge and de Rham realizations are exact functors on $\MT(F_0)$ \cite[1.6, 2.9--2.10]{DG} and the $2$-adic realization is compatible with comparison by Proposition~\ref{prop:real}. Base change to $k'$ keeps the Betti realization, tensors the de Rham realization with $k'$ and restricts the Galois action.
\end{proof}

\subsection{Periods}

Write $\Li_1(1)=0$, the regularized value of \cite[6.7]{DG}.

\begin{lemma}\label{lem:Qper}
Let $c_Q$ be the matrix of the comparison isomorphism of $Q$ in rational Betti and algebraic de Rham bases. Its entries lie in the ring generated over $\Q$ by $2\pi i$, $(2\pi i)^{-1}$ and the numbers $\Li_n(\xi)$, $1\le n\le n_0$, $\xi\in\mu_N(\C)$.
\end{lemma}

\begin{proof}
We have to compute the comparison on functions on $P/D^2$ of weight at most $2n_0$. Deligne and Goncharov \cite[Proposition~\ref{prop:h3a}8]{DG} show that the element $\langle\mathrm{dch}(\sigma)\rangle\tau(2\pi i)$ of $H_\omega(\C)$ carries the $\Q$-form $(P_{1,0})_\omega$ to the Betti $\Q$-form $(P_{1,0})_\sigma$, where $\mathrm{dch}(\sigma)$ is the image of the straight path, $\tau$ is the cocharacter defined by the grading, and $\langle g\rangle$ is the automorphism attached to $g$ \cite[5.11]{DG}. The realization $\omega$ has a rational basis, and $\omega\otimes k$ is the de Rham realization \cite[2.10]{DG}. So in rational bases the matrix $c_Q$ is the matrix of this element acting on the functions on $P/D^2$ of weight at most $2n_0$, up to multiplication by rational matrices.

The factor $\tau(2\pi i)$ acts on functions of weight $2j$ by $(2\pi i)^{\pm j}$. For the other factor, the coefficient of $e_0$ in $\mathrm{dch}(\sigma)$ is zero \cite[Proposition~\ref{prop:h3a}7]{DG}, so $\mathrm{dch}(\sigma)$ lies in $D^1$ \cite[6.7]{DG}. Under the isomorphism $v\mapsto v(1_{1,0})$ of $V_\omega$ with the copy $\Pi_{1,0}$ of the pro-unipotent group $\Pi=\varprojlim\exp(L/\deg\ge n)$ of \cite[5.8]{DG} \cite[Proposition~\ref{prop:h3a}1]{DG}, an element $a$ acts on $\Pi_{0,0}$ by the automorphism $\langle a\rangle_0$ that fixes $e_0$ and sends $e_\zeta$ to $\operatorname{ad}([\zeta]a^{-1})(e_\zeta)$, and on $\Pi_{1,0}$ by $g\mapsto a\cdot\langle a\rangle_0(g)$ \cite[(5.11.4), (5.11.5)]{DG}. If $a$ lies in $D^1$, so does $[\zeta]a$, and $\operatorname{ad}([\zeta]a^{-1})(e_\zeta)\equiv e_\zeta$ modulo $[D^1,D^1]=D^2$; so $\langle a\rangle_0$ is the identity modulo $D^2$, and $a$ acts on $P_{1,0}/D^2$ by left translation by its image. The image of $\mathrm{dch}(\sigma)$ in $D^1V_\omega/D^2V_\omega$ is the exponential of
\begin{equation}\label{eq:dch1}
  \mathrm{dch}^1(\sigma)=\sum_{n,\zeta}\Bigl(\sum_{m\ge1}\frac{\sigma(\zeta^{-m})}{m^n}\Bigr)(\operatorname{ad}e_0)^{n-1}(e_\zeta),
\end{equation}
with the coefficient for $n=1$, $\zeta=1$ replaced by $0$ \cite[6.7]{DG}. The inner sum is $\Li_n(\sigma(\zeta)^{-1})$. Left translation by an element of $D^1/D^2$ changes the coordinates of $P/D^2$ by polynomials with rational coefficients in the coordinates of that element, and only coordinates of weight at most $2n_0$ occur on functions of weight at most $2n_0$. So the entries of $c_Q$ are polynomials over $\Q$ in $(2\pi i)^{\pm1}$ and the numbers $\Li_n(\xi)$, $n\le n_0$.
\end{proof}

\begin{lemma}\label{lem:span}
Let $n\ge2$ and $\xi\in\mu_N(\C)$. Then $\Li_n(\xi)$ lies in the $\Qbar$-span of $\pi^n$ and the numbers $L(n,\psi)$, $\psi\in\Psi_{N,n}$. For $\xi\ne1$, $\Li_1(\xi)=-\log|1-\xi|-i\arg(1-\xi)$ with $\arg(1-\xi)\in\pi\Q$.
\end{lemma}

\begin{proof}
Write $\xi=\zeta_N^a$ and $h(m)=\zeta_N^{am}$, a function on $\Z/N\Z$. For a divisor $d$ of $N$ and a Dirichlet character $\psi$ modulo $N/d$, let $g_{d,\psi}(m)=\psi(m/d)$ if $d\mid m$ and $0$ otherwise. The function $g_{d,\psi}$ is supported on the classes $m$ with $\gcd(m,N)=d$, which $m\mapsto m/d$ maps bijectively onto $(\Z/(N/d)\Z)^\times$, and on this set the characters modulo $N/d$ are linearly independent. Since the number of pairs $(d,\psi)$ is $\sum_{d\mid N}\varphi(N/d)=N$, the functions $g_{d,\psi}$ form a basis of the functions on $\Z/N\Z$ with values in $\Qbar$. Writing $h=\sum c_{d,\psi}g_{d,\psi}$ with $c_{d,\psi}\in\Qbar$ and summing against $m^{-n}$, which is allowed since the series converge absolutely,
\begin{equation}\label{eq:Lidecomp}
  \Li_n(\xi)=\sum_{d\mid N}\sum_{\psi}c_{d,\psi}\,d^{-n}L(n,\psi).
\end{equation}
Let $\psi_0$ be the primitive character inducing $\psi$; its conductor divides $N$, and $L(n,\psi)=L(n,\psi_0)\prod_p(1-\psi_0(p)p^{-n})$, the product over the primes dividing $N$, is an algebraic multiple of $L(n,\psi_0)$. If $\psi_0(-1)=(-1)^{n-1}$, then $\psi_0\in\Psi_{N,n}$. It remains to show that $L(n,\psi_0)\in\Qbar\pi^n$ when $\psi_0(-1)=(-1)^n$.

Let $f$ be the conductor of $\psi_0$ and $\zeta_f=e^{2\pi i/f}$. For $n\ge2$ and $0\le x\le1$ the Fourier series of the Bernoulli polynomial $B_n$ \cite[24.8.3]{DLMF} gives
\[
  B_n(x)=-\frac{n!}{(2\pi i)^n}\sum_{k\ne0}\frac{e^{2\pi ikx}}{k^n},
\]
and grouping $k$ with $-k$, for $x=b/f$ with $0\le b<f$,
\begin{equation}\label{eq:bern}
  \Li_n(\zeta_f^b)+(-1)^n\Li_n(\zeta_f^{-b})=-\frac{(2\pi i)^n}{n!}B_n\Bigl(\frac bf\Bigr).
\end{equation}
For $f=1$ this is Euler's formula $(1+(-1)^n)\zeta(n)=-(2\pi i)^nB_n/n!$. For $f\ge2$, the Gauss sum $\tau(\bar\psi_0)=\sum_{b\bmod f}\bar\psi_0(b)\zeta_f^b$ satisfies $\sum_{b\bmod f}\bar\psi_0(b)\zeta_f^{bm}=\psi_0(m)\tau(\bar\psi_0)$ for every integer $m$: for $\gcd(m,f)=1$ substitute $b\mapsto bm^{-1}$, and for $d=\gcd(m,f)>1$ the sum vanishes, because $\psi_0$ is primitive, hence nontrivial on the kernel of $(\Z/f\Z)^\times\to(\Z/(f/d)\Z)^\times$, and $b\mapsto\zeta_f^{bm}$ is constant on its cosets. Multiplying by $m^{-n}$ and summing gives
\[
  \tau(\bar\psi_0)L(n,\psi_0)=\sum_{b\bmod f}\bar\psi_0(b)\Li_n(\zeta_f^b)=\frac12\sum_{b\bmod f}\bar\psi_0(b)\bigl(\Li_n(\zeta_f^b)+(-1)^n\Li_n(\zeta_f^{-b})\bigr),
\]
where the second equality uses the substitution $b\mapsto-b$ and $\bar\psi_0(-1)=(-1)^n$. By \eqref{eq:bern} the right side lies in $\Qbar\pi^n$, and $\tau(\bar\psi_0)\ne0$ since $|\tau(\bar\psi_0)|^2=f$ for a primitive character. The formula for $\Li_1(\xi)$ is the principal branch of $-\log(1-\xi)$, and $1-\xi=-2i\sin(\pi a/N)e^{\pi ia/N}$ has argument in $\pi\Q$.
\end{proof}

\subsection{The motivic group of $Q$}

Let $H_Q$ be the image of the motivic Galois group of $\MT(\cO_k[1/N])$ for the fiber functor $\omega$ in $\mathrm{GL}(\omega(Q))$, and $U_Q$ the image of its unipotent radical $U$. For $n\ge1$ let
\begin{equation}\label{eq:dn}
  d_n=\dim_\Q\Ext^1_{\MT(\cO_k[1/N])}(\Q(0),\Q(n)).
\end{equation}

\begin{lemma}\label{lem:dn}
For $n\ge2$, $d_n$ is the number of elements of $\Psi_{N,n}$. For $n=1$, $d_1$ is the rank of $\cO_k[1/N]^\times$.
\end{lemma}

\begin{proof}
For $n=1$ the group is $\cO_k[1/N]^\times\otimes\Q$ \cite[1.6]{DG}. For $n\ge2$, Deligne and Goncharov show that the image of the degree $-n$ part of the abelianized Lie algebra $\mathfrak u^{\rm ab}$, which is dual to $\Ext^1(\Q(0),\Q(n))$ \cite[(2.3.1)]{DG}, in $E_n$ is the space $E^+_{\rm distr}$ of \cite[Th\'eor\`eme 6.8(ii)]{DG}, that the map is injective \cite[Th\'eor\`eme 6.8(i)]{DG}, and that these spaces have dimension equal to the number of characters of $(\Z/N\Z)^\times$ of parity $(-1)^{n-1}$ \cite[6.10, Lemme 6.11]{DG}. Every Dirichlet character modulo $N$ is induced by a unique primitive character of conductor dividing $N$, with the same parity, and every such primitive character induces one modulo $N$. So that number is the number of elements of $\Psi_{N,n}$.
\end{proof}

\begin{lemma}\label{lem:HQ}
The group $U_Q$ is abelian, $\Lie U_Q=\bigoplus_{n=1}^{n_0}U_n$ with $\dim U_n=d_n$, the weight cocharacter acts on $U_n$ by the character $t\mapsto t^{-n}$, and $H_Q=\Gm\ltimes U_Q$. In particular $\dim H_Q=1+\sum_{n=1}^{n_0}d_n$.
\end{lemma}

\begin{proof}
We show that the action of $U$ on $\omega(Q)$ factors through $\mathfrak u^{\rm ab}$ truncated in degrees $\ge-n_0$, and that this truncation acts faithfully.

The action of the motivic Galois group on the groupoid of the $P_{b,a}$ goes through the group scheme $V$ of \cite[5.10--5.15]{DG}, and $U$ maps into $D^1V$ \cite[Proposition 6.6]{DG}. An element $g$ of $D^1V_\omega$ acts on $P_{1,0}/D^2$ by left translation by its image in $D^1V/D^2V$, as in the proof of Lemma~\ref{lem:Qper}. Since $D^1V/D^2V$ is abelian, the action of $U$ on $\cO(P/D^2)$ factors through $U\to U^{\rm ab}\to D^1V/D^2V$, and the second map is injective \cite[Th\'eor\`eme 6.8(i)]{DG}. Translation by an element of degree $-n$ of $D^1V_\omega/D^2V_\omega$ moves the coordinates of weight $2n$ by its coordinates in $E_n$, so for $n\le n_0$ it acts faithfully on functions of weight at most $2n_0$, while elements of degree $<-n_0$ act trivially there. Hence $\Lie U_Q$ is the sum of the images $U_n$ of the degree $-n$ parts of $\mathfrak u^{\rm ab}$, $n\le n_0$, each of dimension $d_n$; it is abelian. The grading of $\omega$ gives the cocharacter, which acts on the part of degree $-n$ by $t^{-n}$, and $H_Q=\Gm\ltimes U_Q$ because $Q$ contains Tate objects of different weights.
\end{proof}

\paragraph{Betti coordinates.} As in Section~\ref{sec:V}, let $H_{Q,B}$ be the group of tensor automorphisms of $\omega_B$ on the Tannakian subcategory generated by $Q$ and $U_{Q,B}$ the kernel of its action on the graded pieces of the weight filtration. The Lie algebras of $H_Q$ and $U_Q$ are images of subobjects of $\operatorname{End}(Q)$ \cite[2.8(b)]{DG}, so $\Lie U_{Q,B}=\omega_B(\Lie U_Q)=\bigoplus_nU_{n,B}$ with $\dim U_{n,B}=d_n$; we fix a section of $H_{Q,B}\to\Gm$, so that $H_{Q,B}=\Gm\ltimes U_{Q,B}$ with $\Gm$ acting on $U_{n,B}$ by $t^{-n}$.

\begin{lemma}\label{lem:ext}
Let $1\le n\le n_0$ and $e\in\Ext^1_{\MT(\cO_k[1/N])}(\Q(0),\Q(n))$, with extension $E_e$. Then $E_e$ lies in the Tannakian subcategory generated by $Q$, and the action of $U_Q$ on $\omega(E_e)$ is $u\mapsto\langle e,u_n\rangle$, where $u_n$ is the component of $u$ in $U_n$ and $\langle\ ,\ \rangle$ is the duality of \cite[(2.3.1)]{DG}.
\end{lemma}

\begin{proof}
The unipotent radical $U$ acts on $\omega(E_e)$ through $U^{\rm ab}$, by the pairing of its degree $-n$ part with $e$: the projection of $\Lie U^{\rm ab}=\prod_n\Ext^1(\Q(0),\Q(n))^\vee\otimes\Q(n)$ on its $n$-th factor gives the action of $\Lie U$ on the extensions of $\Q(0)$ by $\Q(n)$ \cite[(2.8.2)]{DG}. By the proof of Lemma~\ref{lem:HQ}, the map from this part to $U_n$ is an isomorphism. An element of the motivic Galois group that acts trivially on $\omega(Q)$ has trivial component in $\Gm$, because $Q$ has graded pieces of weights $0$ and $2$, and its component in $U$ has zero image in the degree $-n$ part of $U^{\rm ab}$; so it acts trivially on $\omega(E_e)$, and the action of the motivic Galois group on $\omega(E_e)$ factors through $H_Q$. The map from the motivic Galois group onto its image $H_Q$ is faithfully flat, so the representations of $H_Q$ are identified with the representations of the motivic Galois group that factor through $H_Q$ \cite[proof of Proposition 2.21(a)]{DM}. Since $\omega(Q)$ is a faithful representation of $H_Q$, $Q\oplus Q^\vee$ is a tensor generator of the representations of $H_Q$ \cite[Proposition 2.20(b) and its proof]{DM}, and these representations form the Tannakian subcategory generated by $Q$. So $E_e$ lies in it.
\end{proof}

\subsection{Density}

\begin{lemma}\label{lem:injS}
Let $K$ be a number field, $\Sigma$ a finite set of finite places of $K$ and $n\ge1$. The $2$-adic realization map
\[
  \Ext^1_{\MT(\cO_{K,\Sigma})}(\Q(0),\Q(n))\otimes_\Q\Q_2\longrightarrow H^1(K,\Q_2(n))
\]
is injective.
\end{lemma}

\begin{proof}
For $n\ge2$ the group is the same in $\MT(K)$ \cite[1.6]{DG}, and the proof of Lemma~\ref{lem:inj} applies to every number field: it uses the finite generation of $H^1_{\rm mot}(K,\Z(n))$, the injection of its reduction modulo $2^a$ into $H^1(K,\Z/2^a(n))$, and Proposition~\ref{prop:real}(3), none of which depends on the field. For $n=1$ the group is $A\otimes\Q$ with $A=\cO_{K,\Sigma}^\times$, which is finitely generated by Dirichlet's unit theorem, and Kummer theory gives injections $A/A^{2^a}\hookrightarrow H^1(K,\Z/2^a(1))$. By Proposition~\ref{prop:real}(3) the realization of the class of $u\in A$ is the Kummer class of $u$. The inverse limit argument of Lemma~\ref{lem:inj} then gives injectivity on $A\otimes\Z_2$, hence on $A\otimes\Q_2$.
\end{proof}

\begin{lemma}\label{lem:splitW}
Let $n\ne0$ be an integer and let $\Gm$ act on a finite-dimensional $\Q_2$-vector space $W$ by $t\cdot w=t^nw$. Let $T\subseteq\Gm\ltimes W$ be a closed connected subgroup that maps onto $\Gm$ and meets $W$ only in the identity. Then $T=(1,a)\,\Gm\,(1,a)^{-1}$ for some $a\in W$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:split} applies with $\Q_2$ replaced by $W$: the projection $T\to\Gm$ is an isomorphism, $T=\{(t,c(t))\}$ with $c(ts)=c(t)+t^nc(s)=c(s)+s^nc(t)$, and fixing $s$ with $s^n\ne1$ gives $c(t)=(1-t^n)a$ with $a=(1-s^n)^{-1}c(s)$.
\end{proof}

Let $k'\supseteq F_0$ be a number field, $\rho$ the action of $\operatorname{Gal}(\Qbar/k')$ on $\omega_B(Q)\otimes\Q_2$ through the $2$-adic realization and Proposition~\ref{prop:real}(1), and $\Gamma$ the Zariski closure of its image. The group $\operatorname{Gal}(\Qbar/k')$ acts on the $2$-adic realizations of all objects of the Tannakian subcategory of $\MT(\cO_k[1/N])$ generated by $Q$, compatibly with morphisms and tensor products, so by Proposition~\ref{prop:real}(1) it acts by tensor automorphisms of $\omega_B\otimes\Q_2$ and $\Gamma\subseteq H_{Q,B,\Q_2}$.

\begin{proposition}\label{prop:Qdense}
The identity component of $\Gamma$ is $H_{Q,B,\Q_2}$. In particular the group $G_Q$ of Theorem~\ref{thmA} has dimension $1+\sum_{n=1}^{n_0}d_n$.
\end{proposition}

\begin{proof}
Let $\Gamma^\circ$ be the identity component and $N'=\Gamma^\circ\cap U_{Q,B,\Q_2}$. We have to show that $N'=U_{Q,B,\Q_2}$; then $\Gamma^\circ$, which maps onto $\Gm$ by the argument of Lemma~\ref{lem:Nlist}, is $H_{Q,B,\Q_2}$.

The group $N'$ is a closed subgroup of a vector group, hence a linear subspace, normal in $\Gamma^\circ$ and stable under $\Gm$, since $(t,u)$ acts on the abelian group $U_{Q,B}$ through $t$. So $N'=\bigoplus_nN'_n$ with $N'_n\subseteq U_{n,B,\Q_2}$, because the characters $t^{-n}$ are distinct. Suppose $N'_n\ne U_{n,B,\Q_2}$ for some $n$. The subspace $R=N'_n\oplus\bigoplus_{m\ne n}U_{m,B,\Q_2}$ is normal in $H_{Q,B,\Q_2}$, and the quotient is
\[
  p:H_{Q,B,\Q_2}\longrightarrow\Gm\ltimes W,\qquad W=U_{n,B,\Q_2}/N'_n\ne0 .
\]
The group $T=p(\Gamma^\circ)$ maps onto $\Gm$, and $T\cap W$ is trivial: if $h\in\Gamma^\circ$ and $p(h)\in W$, then $h\in U_{Q,B}\cap\Gamma^\circ=N'\subseteq R$. By Lemma~\ref{lem:splitW}, $T$ is conjugate to $\Gm$ by an element $a\in W$. Let $k''$ be the finite extension of $k'$ with $\rho^{-1}(\Gamma^\circ(\Q_2))=\operatorname{Gal}(\Qbar/k'')$. Writing $p(\rho(\gamma))=(\chi(\gamma),w(\gamma))$, the cocycle $w$ restricted to $\operatorname{Gal}(\Qbar/k'')$ is the coboundary of $a$.

Choose a nonzero linear form $\lambda$ on $U_{n,B,\Q_2}$ vanishing on $N'_n$. Applying $\omega_B$ to \cite[(2.8.2)]{DG} and fixing a generator of $\omega_B(\Q(n))$ identifies the linear forms on $U_{n,B,\Q_2}$ with $\Ext^1(\Q(0),\Q(n))\otimes\Q_2$. So $\lambda=\sum_jc_je_j$ with $c_j\in\Q_2$ not all zero and $e_j$ a basis of $\Ext^1(\Q(0),\Q(n))$, and by Lemma~\ref{lem:ext} $\lambda\circ w$ is the cocycle of the Galois action on $\bigoplus_j\omega_B(E_{e_j})\otimes\Q_2$ combined with the coefficients $c_j$. The extensions $E_{e_j}$ are defined over $k$, so this cocycle is the restriction to $\operatorname{Gal}(\Qbar/k'')$ of a cocycle of $\operatorname{Gal}(\Qbar/k)$, whose class is $\sum_jc_j\,r(e_j)$ by Proposition~\ref{prop:real}(1), where $r$ is the realization map of Lemma~\ref{lem:injS} for $K=k$ and $\Sigma$ the primes above $N$. This class restricts to zero on $\operatorname{Gal}(\Qbar/k'')$, and since corestriction after restriction is multiplication by $[k'':k]$ on $H^1(k,\Q_2(n))$, it is zero. This contradicts Lemma~\ref{lem:injS}.
\end{proof}

\subsection{Frobenius}

Let $M$ be a finite sum of $1$-motives over a number field $k'\supseteq F_0$ and $S=M\oplus Q$ over $k'$. By Lemma~\ref{lem:Qpres} and Proposition~\ref{prop:h3a}, $S$ is a compatibly presented system. As in Section~\ref{sec:proofmain}, choose a prime $\mathfrak p$ of $k'$ not above $2N$ at which $M$ has good reduction, with residue field of order $q$, and $m\ge1$ with $f=\rho_S(\mathrm{Frob}_{\mathfrak p})^m\in G_S(\Q_2)$; the realization of $Q$, an object of $\MT(\cO_k[1/N])$, is unramified at $\mathfrak p$ by \cite[Proposition 1.7]{DG}. The proof there uses only that the realization of $\Q(1)$ is $\Q_2(1)$, that Kummer extensions realize to Kummer representations, and that a representation with a weight filtration whose consecutive two-step pieces are unramified is unramified \cite[Lemme 1.8]{DG}; for the realization of Proposition~\ref{prop:real} the second point is Proposition~\ref{prop:real}(3) with $n=1$. The proof of Lemma~\ref{lem:proj} applies to $S$ without change: $G_S\subseteq G_M\times G_Q$ and both projections and their differentials are surjective. Write $f=(f_M,f_Q)$. Fix an embedding of $\Qbar_2$ in $\C$.

\begin{lemma}\label{lem:frobQ}
For $1\le n\le n_0$, the generalized eigenspace of $\Ad(f_Q)$ on $\Lie G_Q\otimes\Qbar_2$ for the eigenvalue $q^{nm}$ has dimension at least $d_n$.
\end{lemma}

\begin{proof}
For $j\ge1$ let $\mathcal E_j\subseteq\gl(\omega_B(Q)\otimes\Q_2)$ be the space of endomorphisms $x$ with $x(W_w)\subseteq W_{w-2j}$ for all $w$, and $\mathcal F_j=\Lie G_Q\cap\mathcal E_j$. Since $f_Q$ preserves the weight filtration, $\Ad(f_Q)$ preserves $\mathcal E_j$ and $\mathcal F_j$. Frobenius acts on $\Q_2(-w/2)$ by $q^{-w/2}$, so $f_Q$ acts on $\mathrm{gr}^W_w$ by $q^{-wm/2}$, and $\Ad(f_Q)$ acts on
\[
  \mathcal E_n/\mathcal E_{n+1}\cong\bigoplus_w\operatorname{Hom}(\mathrm{gr}^W_w,\mathrm{gr}^W_{w-2n})
\]
by the scalar $q^{-(w-2n)m/2}q^{wm/2}=q^{nm}$. The space $\mathcal F_n/\mathcal F_{n+1}$ embeds in $\mathcal E_n/\mathcal E_{n+1}$, so $\Ad(f_Q)$ has the single eigenvalue $q^{nm}$ on it. By Proposition~\ref{prop:Qdense}, $\Lie G_Q=\Lie H_{Q,B}\otimes\Q_2$ contains $\bigoplus_{l\ge n}U_{l,B}\otimes\Q_2\subseteq\mathcal F_n$, In the splitting of the weight filtration given by the section of $H_{Q,B}\to\Gm$, an element of $U_{l,B}$ maps $\mathrm{gr}^W_w$ to $\mathrm{gr}^W_{w-2l}$; so an element $\sum_{l\ge n}x_l$ with $x_l\in U_{l,B}\otimes\Q_2$ lies in $\mathcal E_{n+1}$ only if $x_n=0$. Hence the image of $\bigoplus_{l\ge n}U_{l,B}\otimes\Q_2$ in $\mathcal F_n/\mathcal F_{n+1}$ has dimension $d_n$. Since $\Ad(f_Q)$ preserves the filtration $\mathcal F_1\supseteq\mathcal F_2\supseteq\cdots$, the multiplicity of $q^{nm}$ in its characteristic polynomial on $\Lie G_Q\otimes\Qbar_2$ is at least $\dim\mathcal F_n/\mathcal F_{n+1}\ge d_n$, and this multiplicity is the dimension of the generalized eigenspace.
\end{proof}

\begin{proposition}\label{prop:count}
With $M$, $k'$ and $S=M\oplus Q$ as above, $\dim G_S\ge\dim G_M+\sum_{n=2}^{n_0}d_n$.
\end{proposition}

\begin{proof}
Let $K=\ker(dp_M:\Lie G_S\to\Lie G_M)$, so that $\dim G_S=\dim G_M+\dim K$ by Lemma~\ref{lem:proj}. For $2\le n\le n_0$ let $Y_n\subseteq\Lie G_S\otimes\Qbar_2$ be the generalized eigenspace of $\Ad(f)$ for the eigenvalue $q^{nm}$. The projections commute with conjugation by $f$, so $dp_M(Y_n)$ lies in the generalized eigenspace of $\Ad(f_M)$ on $\Lie G_M\otimes\Qbar_2$ for $q^{nm}$, which is zero by Lemma~\ref{lem:frobM}, since $q^{nm}>q^m$. Hence $Y_n\subseteq K\otimes\Qbar_2$. A surjective linear map that commutes with two endomorphisms maps each generalized eigenspace of the first onto the generalized eigenspace of the second for the same eigenvalue; so by Lemma~\ref{lem:proj} and Lemma~\ref{lem:frobQ}, $\dim Y_n\ge d_n$. The spaces $Y_n$ belong to distinct eigenvalues, so their sum is direct, and $\dim K\ge\sum_{n=2}^{n_0}d_n$.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:LF1} and~\ref{thm:LQbar} and Corollary~\ref{cor:N4}}

\begin{proof}[Proof of Theorem~\ref{thm:LF1}]
Suppose that a finite subfamily of the values is algebraically dependent over $F_1$. Choose $N$ divisible by the conductors and $n_0$ at least the arguments of its members; then $\Lambda=\Lambda_{N,n_0}$ is algebraically dependent over $F_1$. A polynomial relation over $F_1$ has finitely many coefficients, each a rational function over $\Qbar$ of periods of finitely many $1$-motives. Let $M$ be the sum of these $1$-motives and of the Kummer $1$-motives $[\Z\to\Gm,\ 1\mapsto1-\zeta_N^a]$, $1\le a\le N-1$, and of $[\Z\to\Gm,\ 1\mapsto2]$, over a number field $k'\supseteq F_0$ over which all are defined. Then $\Lambda$ is algebraically dependent over $\Qbar(c_M)$, so
\begin{equation}\label{eq:dep}
  \trdeg_{\Qbar}\Qbar(c_M)(\Lambda)<\trdeg_{\Qbar}\Qbar(c_M)+|\Lambda| ,
\end{equation}
and $\pi$ and the numbers $\log(1-\zeta_N^a)$ lie in $\Qbar(c_M)$. Let $S=M\oplus Q$ over $k'$. By Lemmas~\ref{lem:Qper} and~\ref{lem:span}, $\Qbar(c_S)=\Qbar(c_M,c_Q)\subseteq\Qbar(c_M)(\Lambda)$. By Lemma~\ref{lem:dn}, $\sum_{n=2}^{n_0}d_n=|\Lambda|$. Theorem~\ref{thmA}, Proposition~\ref{prop:count} and Proposition~\ref{prop:h3b} give
\[
  \trdeg_{\Qbar}\Qbar(c_S)\ge\dim G_S\ge\dim G_M+|\Lambda|\ge\trdeg_{\Qbar}\Qbar(c_M)+|\Lambda| ,
\]
which contradicts \eqref{eq:dep}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:LQbar}]
Let $\mathcal K$ be the field generated over $\Qbar$ by $\pi$, the numbers $\log|1-\zeta_N^a|$, $a\in A$, and $\Lambda=\Lambda_{N,n_0}$. By Lemmas~\ref{lem:Qper} and~\ref{lem:span}, $\Qbar(c_Q)\subseteq\mathcal K$, since every $\log|1-\zeta_N^a|$ is a rational combination of those with $a\in A$. The numbers $1-\zeta_N^a$ are units of $\cO_k[1/N]$, and $u\mapsto\log|\sigma(u)|$ is a homomorphism from $\cO_k[1/N]^\times$ to $\R$, so $|A|\le d_1$. By Theorem~\ref{thmA} applied to $Q$ over $F_0$ (Lemma~\ref{lem:Qpres}) and Proposition~\ref{prop:Qdense},
\[
  \trdeg_{\Qbar}\mathcal K\ge\trdeg_{\Qbar}\Qbar(c_Q)\ge1+d_1+\sum_{n=2}^{n_0}d_n\ge1+|A|+|\Lambda| .
\]
The field $\mathcal K$ is generated over $\Qbar$ by $1+|A|+|\Lambda|$ elements, so equality holds and these elements are algebraically independent.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:N4}]
Take $N=4$ and $n_0=3$ in Theorem~\ref{thm:LQbar}. The numbers $|1-i|=|1+i|=\sqrt2$ and $|1-(-1)|=2$ give the span $\Q\log2$, so $A=\{1\}$ and $\log|1-i|=\frac12\log2$. The primitive characters of conductor dividing $4$ are the trivial character and the character $\chi_{-4}$ of conductor $4$, which is odd. So $\Psi_{4,2}=\{\chi_{-4}\}$ and $\Psi_{4,3}=\{\mathbf 1\}$, and $\Lambda_{4,3}=(L(2,\chi_{-4}),L(3,\mathbf 1))=(G,\zeta(3))$.
\end{proof}

\begin{remark}\label{rem:bass}
The proof of Theorem~\ref{thm:LQbar} shows also that $|A|=d_1$, that is, that the logarithms of the absolute values of the cyclotomic units $1-\zeta_N^a$ span a space of dimension equal to the rank of $\cO_k[1/N]^\times$; this is the theorem of Bass used by Deligne and Goncharov \cite[6.10]{DG}, here as a consequence of Theorem~\ref{thmA}.
\end{remark}

\section{Periods of \texorpdfstring{$1$}{1}-motives with complex multiplication}\label{sec:cm}

Theorem~\ref{thmC} enters the proof of Theorem~\ref{thm:main} only through Proposition~\ref{prop:h3b}. For $1$-motives whose abelian part has complex multiplication, the theorem of Pohlmann included in Theorem~\ref{thm:jossen} replaces it.

Let $\mathcal C$ be the class of $1$-motives $M$ over $\Qbar$ such that the abelian variety $\mathrm{gr}^W_{-1}M$ is zero or of CM type, and let $F_1^{\mathrm{CM}}\subseteq F_1$ be the field generated over $\Qbar$ by the periods of the $1$-motives in $\mathcal C$. The Kummer $1$-motives $[\Z\to\Gm,\ 1\mapsto\alpha]$, $\alpha\in\Qbar^\times$, lie in $\mathcal C$, so $F_1^{\mathrm{CM}}$ contains $\pi$ and the logarithms of all nonzero algebraic numbers.

\begin{lemma}\label{lem:cmsum}
A finite direct sum of $1$-motives in $\mathcal C$ lies in $\mathcal C$.
\end{lemma}

\begin{proof}
The abelian part of a direct sum is the product of the abelian parts. An abelian variety is of CM type if and only if each of its simple factors up to isogeny is, so a product of abelian varieties of CM type is of CM type.
\end{proof}

\begin{proposition}\label{prop:cmbound}
Let $M\in\mathcal C$ be defined over a number field $k$. Then $G_M=\MT(M)_{\Q_2}$, and $\trdeg_{\Qbar}\Qbar(c_M)\le\dim G_M$.
\end{proposition}

\begin{proof}
We show first that $G_M=\MT(M)_{\Q_2}$. The abelian part of $M$ is zero or of CM type, so by Theorem~\ref{thm:jossen}, applied with $\ell=2$, the Mumford--Tate conjecture holds for it at $2$, and hence for $M$ at $2$. Lemma~\ref{lem:mtg} gives $G_M=\MT(M)_{\Q_2}$.

For the inequality, Theorem~\ref{thm:andre} with $K=\Qbar$ gives $\trdeg_{\Qbar}\Qbar(c_M)\le\dim\MT(M)=\dim G_M$.
\end{proof}

\begin{theorem}\label{thm:cm}
Assume Theorem~\ref{thmA}. Then $G$ is transcendental over $F_1^{\mathrm{CM}}$.
\end{theorem}

\begin{proof}
Suppose $G$ is algebraic over $F_1^{\mathrm{CM}}$. The proof of Lemma~\ref{lem:reduce}, with $F_1^{\mathrm{CM}}$ in place of $F_1$, gives a number field $k\supseteq F$ and a finite sum $M$ of $1$-motives in $\mathcal C$ and of the Kummer $1$-motive, with $\pi,\log2\in\Qbar(c_M)$ and $G$ algebraic over $\Qbar(c_M)$. By Lemma~\ref{lem:cmsum}, $M\in\mathcal C$. Put $S=M\oplus V$ over $k$. As in the proof of Theorem~\ref{thm:main}, $S$ is compatibly presented by Propositions~\ref{prop:pres} and~\ref{prop:h3a}, and $\Qbar(c_S)$ is algebraic over $\Qbar(c_M)$ by Lemma~\ref{lem:field}. By Theorem~\ref{thmA}, Proposition~\ref{prop:jump} and Proposition~\ref{prop:cmbound},
\[
  \trdeg_{\Qbar}\Qbar(c_M)=\trdeg_{\Qbar}\Qbar(c_S)\ge\dim G_S\ge\dim G_M+1\ge\trdeg_{\Qbar}\Qbar(c_M)+1,
\]
a contradiction.
\end{proof}

\begin{corollary}\label{cor:logs}
Assume Theorem~\ref{thmA}. Then $G$ is transcendental over the field generated over $\Qbar$ by $\pi$ and the logarithms of all nonzero algebraic numbers.
\end{corollary}

\begin{proof}
This field is contained in $F_1^{\mathrm{CM}}$, by the remark before Lemma~\ref{lem:cmsum}; apply Theorem~\ref{thm:cm}.
\end{proof}

\begin{corollary}\label{cor:LCM}
Assume Theorem~\ref{thmA}. The values $L(n,\chi)$, for $n\ge2$ and $\chi$ a primitive Dirichlet character with $\chi(-1)=(-1)^{n-1}$, are algebraically independent over $F_1^{\mathrm{CM}}$, and in particular over the field generated over $\Qbar$ by $\pi$ and the logarithms of all nonzero algebraic numbers.
\end{corollary}

\begin{proof}
In the proof of Theorem~\ref{thm:LF1}, take the $1$-motives in $\mathcal C$; the Kummer $1$-motives used there lie in $\mathcal C$, so $M\in\mathcal C$ by Lemma~\ref{lem:cmsum}. Proposition~\ref{prop:count} holds for every finite sum of $1$-motives, and Proposition~\ref{prop:cmbound} replaces Proposition~\ref{prop:h3b}, so the same chain of inequalities gives a contradiction without Theorem~\ref{thmC}. The second statement follows as in Corollary~\ref{cor:logs}.
\end{proof}

\begin{remark}\label{rem:cm}
Jossen \cite[Introduction]{Jossen} lists further abelian varieties for which the Mumford--Tate conjecture is known, among them elliptic curves (Serre). The proof of Theorem~\ref{thm:cm} needs a class closed under finite products, because of the sum $M$ in Lemma~\ref{lem:reduce}; this is why we restrict to CM type. For Theorem~\ref{thm:jossen} we read the introduction and the statement of Theorem 1 of \cite{Jossen}; we have not read its proof. In Pohlmann's paper \cite{Pohlmann} we read the introduction and the statements of Theorems 1--4, which concern Tate classes and Hodge classes on abelian varieties of CM type; the Mumford--Tate conjecture for these varieties is deduced from them as stated in \cite[Introduction]{Jossen} and \cite[Lemma 4.17]{Commelin}.
\end{remark}

\section{Proofs of Theorems~\ref{thm:exponent} and~\ref{thm:formal}}\label{sec:formalproofs}

By Theorem~\ref{rel:approx}, for Theorem~\ref{thm:exponent} it is enough to show that $G$ lies in $\mathcal F$; Proposition~\ref{prop:member} does this with an explicit path on the projective line minus $0$ and $1$.

\begin{proposition}\label{prop:member}
$G\in\mathcal{F}$.
\end{proposition}

\begin{proof}
On the curve $\mathbb{G}_m$ the loop $s\mapsto e^{2\pi i s}$, with endpoints $1$, gives $\int\omega_0=2\pi i$, and the segment from $1$ to $2$ gives $\log2$. On the curve $\mathbb{A}^1\setminus\{0,1\}$ take the segment $\sigma$ from $\tfrac12$ to $i$, which avoids $0$ and $1$. Since $-\log(1-t)=\log2+\int_{1/2}^t\omega_1$ and $\Li_2(\tfrac12)=\pi^2/12-(\log2)^2/2$,
\[
  \Li_2(i)=\frac{\pi^2}{12}-\frac{(\log 2)^2}{2}+\log 2\int_\sigma\omega_0+\int_\sigma\omega_1\omega_0 ,
\]
with $\omega_1$ the inner form. By \eqref{eq:li2i}, $G=-i\bigl(\Li_2(i)+\pi^2/48\bigr)$, a polynomial over $\Q(i)$ in elements of $\mathcal{F}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exponent}]
$G$ is real and irrational \cite{OAIcat}, and $G\in\mathcal F$ by Proposition~\ref{prop:member}. By Theorem~\ref{rel:approx}, $\mu(G)=2$.
\end{proof}

The Lean form of Theorem~\ref{rel:approx} counts denominators rather than pairs. The following lemma shows that the two give the same exponent, so that the formal statement of Appendix~A is Theorem~\ref{thm:exponent}.

\begin{lemma}\label{lem:mudef}
Let $x$ be an irrational real number and $w$ a real number. The following are equivalent:
\begin{enumerate}
\item there are infinitely many pairs of integers $(p,q)$ with $q\ge1$ and $0<|x-p/q|<q^{-w}$;
\item there are infinitely many positive integers $n$ for which some integer $m$ satisfies $x\ne m/n$ and $|x-m/n|<n^{-w}$.
\end{enumerate}
Consequently the irrationality exponent of $x$, the supremum of the real numbers $w$ satisfying (1), equals the supremum of the real numbers $w$ satisfying (2), which is the quantity in the formal statement.
\end{lemma}

\begin{proof}
If $w\le0$, both conditions hold: for every $n\ge1$ the integer $m=\lfloor nx\rfloor$ satisfies $0<|x-m/n|<1\le n^{-w}$, since $x$ is irrational. Let $w>0$. If (2) holds, the pairs $(m,n)$ obtained for distinct $n$ are distinct, so (1) holds. If (1) holds, every pair satisfies $|x-p/q|<1$, and for a fixed $q$ at most $2q+1$ integers $p$ do, so the pairs involve infinitely many denominators $q$, and (2) holds. The two sets of exponents are therefore equal, and so are their suprema.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formal}]
By Theorem~\ref{rel:logs}, $\pi$ and $\log2$ are algebraically independent over $\Qbar$, and by Theorem~\ref{rel:F1} they lie in $F_1$. By Theorem~\ref{rel:dirichlet}, $G$ and $\zeta(3)$ are algebraically independent over $F_1$. Lemma~\ref{lem:tower}, with $L=F_1$ and $b=(G)$ or $b=(G,\zeta(3))$, gives both statements.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}
The same argument with the endpoint $i$ replaced by another algebraic point $z$ of $X$ should give the analogous statement for $\pi$, the logarithms of the units that occur and $D(z)$, the Bloch--Wigner dilogarithm of $z$, whenever the corresponding classes are not zero. We have not pursued this.
\end{remark}

\begin{remark}\label{rem:otherL}
The proof of Proposition~\ref{prop:jump} uses only that $\Lie G_V$ contains a nonzero element lowering the weight by more than $2$, the largest drop for $1$-motives. Proposition~\ref{prop:count} uses the same fact for all elements of the Galois image of $Q$ that lower the weight by $2n\ge4$; counting them gives the joint independence over $F_1$ in Theorem~\ref{thm:LF1}. The count needs the whole Galois image of $Q$ in these weights, which Proposition~\ref{prop:Qdense} provides because that image is abelian.
\end{remark}

\begin{remark}
Theorems~\ref{thm:main}, \ref{thm:LF1} and~\ref{thm:LQbar}, Corollaries~\ref{cor:main} and~\ref{cor:N4}, Proposition~\ref{prop:direct}, Theorem~\ref{thm:cm}, Corollaries~\ref{cor:logs} and~\ref{cor:LCM} and the theorems of Section~\ref{sec:release} depend on preprints and formal results that have not been refereed; Section~\ref{sec:L} uses in addition the presentation of \cite[Proposition 3.1]{Ryan}. Theorem~\ref{thmA} depends in turn on the foundational preprints of the same release. The release's description of its Lean formalization \cite{Scope} states that the formal statements do not cover the general tensor bounds, the adelic comparison of Hodge filtrations or the monodromy theorem for period relations.
\end{remark}

\section{Conclusion}\label{sec:conclusion}

We proved that Catalan's constant is transcendental over the field generated by the periods of $1$-motives, that the non-critical primitive Dirichlet $L$-values are algebraically independent over that field, and that $\pi$, $\log2$ and $G$ are algebraically independent over $\Qbar$, assuming two results of the preprints released by OpenAI on 12 December 2026: the period orbit bound of \cite{Mono} and the Mumford--Tate conjecture for abelian varieties of \cite{MTpre}. The independence of $\pi$, $\log2$ and $G$, and the transcendence of $G$ over $\pi$ and the logarithms of algebraic numbers, need only the first, and so do the independence of the non-critical values over $\pi$ and the logarithms of algebraic numbers, the independence over $\Qbar$ of $\pi$, the logarithms of cyclotomic units and the non-critical values of a given level, and that of $\pi$, $\log2$, $G$ and $\zeta(3)$. The motive of paths of Section~\ref{sec:V} is presented with published results and a suspension step proved in Appendix~C, the depth-one motive of Section~\ref{sec:L} with the presentation of \cite{Ryan}, and their $2$-adic realizations are compared with their Betti realizations through a theorem of Ayoub (Proposition~\ref{prop:real}). From formal theorems of the release we deduced that $\mu(G)=2$ and the independence of $\pi$, $\log2$, $G$ and $\zeta(3)$, and we checked these deductions in Lean. The Lean proof of the release's theorem on Dirichlet $L$-values reduces it to the period conjecture for a class of geometric systems (Appendix~B). We read \cite[Sections 1--3]{Goel} and \cite{GoelPC}; given their inputs, we found no gap, and the one input they use beyond ours is the theorem of Kupers, Rudenko and Sierra, which we did not read.

Three questions remain open. The first is a proof in prose of the approximation theorem used for Theorem~\ref{thm:exponent}, or of its case for $G$. The second is the refereeing of the two preprint results on which Theorems~\ref{thm:main} and~\ref{thm:LF1} depend, of the preprint of Ayoub used in Proposition~\ref{prop:real}, and of the presentation of \cite{Ryan} used in Lemma~\ref{lem:Qpres}. For the field $F_1^{\mathrm{CM}}$ of Section~\ref{sec:cm}, Theorem~\ref{thmC} is not needed. The third concerns effectiveness: Theorem~\ref{thm:exponent} gives no explicit constant $c$ with $|G-p/q|>c\,q^{-2-\varepsilon}$, while the determinant methods cited in the introduction give explicit, if large, exponents.

\section*{Code and data}
\sloppy
The Lean file, the change to the release, the build scripts and the record of the build are in the folder \texttt{independence} of the repository \url{https://github.com/MarcosCarreira/catalan-designs}.

\section*{Acknowledgement}
This paper was prepared with the assistance of Claude (Anthropic), which drafted the argument and the text from the author's instructions and from the cited preprints. The Lean build was run by the author on a rented cloud machine; its record is in the repository above. The author is responsible for the content.

\clearpage
\section*{Appendices}

\subsection*{Appendix A. The Lean formalization}
In the Lean formalization of the release \cite{Repo}, Theorem~\ref{rel:approx} is \texttt{irrationality\_exponent} \cite{Scope}, Theorem~\ref{rel:logs} is \texttt{MixedTate.algebraicIndependent\_pi\_primeLogs}, Theorem~\ref{rel:dirichlet} is \texttt{MixedTate.DirichletOverOne.assembled}, and Theorem~\ref{rel:F1} is \texttt{MixedTate.logField\_le\_F1} with \texttt{tatePeriod\_mem\_iff\_pi}. We found no proof in prose of Theorems~\ref{rel:approx} and~\ref{rel:dirichlet} among the twelve preprints of the release dated 11 December 2026; the Lean documentation of Theorem~\ref{rel:dirichlet} refers to a theorem label that does not occur in them.

Our file \texttt{CatalanExponent.lean} contains the deduction of Section~\ref{sec:formalproofs} and a proof of Theorem~\ref{thm:exponent}. It is compiled inside the folder \texttt{lean/} of the release, with the Lean version and dependencies the release pins, and imports the modules of the release that contain Theorems~\ref{rel:approx}--\ref{rel:F1}. Its statements use only notions of Mathlib, so they can be read without the definitions of the release:
\begin{itemize}
\item \texttt{catalan\_irrationality\_exponent}: with $G$ defined by its series, the supremum, over the real numbers $w$ for which there are infinitely many positive integers $n$ and integers $m$ with $G\ne m/n$ and $|G-m/n|<n^{-w}$, is $2$; by Lemma~\ref{lem:mudef} this is Theorem~\ref{thm:exponent};
\item \texttt{G\_hasSum}: the series defining $G$ converges absolutely to $G$, so the Lean sum is the usual sum;
\item \texttt{pi\_log2\_G\_algebraicIndependent} and \texttt{pi\_log2\_G\_zeta3\_algebraicIndependent}: the families $(\pi,\log2,G)$ and $(\pi,\log2,G,\zeta(3))$ of complex numbers are algebraically independent over the algebraic closure of $\Q$ in $\C$; this is Theorem~\ref{thm:formal}.
\end{itemize}
The proof of Theorem~\ref{thm:formal} follows Section~\ref{sec:formalproofs}, with Mathlib's lemma \texttt{AlgebraicIndependent.\allowbreak sumElim\_of\_tower} for the tower argument. The proof of Theorem~\ref{thm:exponent} differs from Section~\ref{sec:formalproofs} in one step: membership of $G$ in $\mathcal F$ comes from the release theorem \texttt{DirichletCurve.\allowbreak assemblyStep}, which places the Dirichlet $L$-values of its family in that field and has no proof in prose among the preprints; Proposition~\ref{prop:member} is not formalized. To apply Theorem~\ref{rel:logs}, the file switches off one instance on $\C$, as the release's challenge file does; it then switches the instance back on and checks that the theorem, stated again with Mathlib's default instances, is the same statement.

On 14 December 2026 we built the $4758$ modules of the release that the file imports and compiled the file. The release was used unchanged except for one file: from \texttt{Deep/\allowbreak Absolute/\allowbreak PPOmegaAction.lean} we removed three lemmas, \texttt{trunc\_preserves}, \texttt{rg\_toTrunc\_cut} and \texttt{snTruncate\_zero}, which no other declaration of the release uses; a build that succeeds without them confirms that nothing depends on them. Two of them allow twenty times Lean's default amount of work, and their checks did not fit in $247$ GB of memory. With this change the build took about three hours on a $32$-core machine, and its largest module needed about $115$ GB of memory. Lean reports that each of the statements above depends on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} only. The kernel checker \texttt{leanchecker}, which replays declarations through Lean's kernel independently of the compiler, accepted our file, the modified module \texttt{Deep.\allowbreak Absolute.\allowbreak PPOmegaAction}, and the module \texttt{Deep.\allowbreak Absolute.\allowbreak PPProjective}, whose kernel check is the largest of the build. The stronger mode \texttt{leanchecker --fresh}, which also replays every module that the file imports from scratch, on one core, was started on our file and stopped at its limit of $120$ minutes without a result.

We also scanned the Lean sources of the release as text. The module containing \texttt{irrationality\_exponent} imports $951$ modules of the release (about $282{,}000$ lines) besides Mathlib. After comments are removed, they contain no \texttt{sorry}, \texttt{admit}, \texttt{axiom} declaration, \texttt{native\_decide}, \texttt{implemented\_by}, \texttt{extern}, \texttt{opaque} or \texttt{unsafe}. Four modules define tactics; the proof terms these tactics produce are checked by Lean's kernel like any other. The release's comparator, which checks that the compiled statement and definitions match the challenge file, did not run in our environment because of a version mismatch of its tools; compared by hand, the definitions of the iterated integral and of the field, the notation for the algebraic numbers and the statement of \texttt{irrationality\_exponent} are identical in the challenge file and in the module.

The Lean file, the change to the release, the build scripts and the record of the build are in the repository given under Code and data.

\subsection*{Appendix B. The Lean proof of the theorem on Dirichlet values}
\sloppy
File names refer to the folder \texttt{lean/OAI/NumberTheory/Transcendence} of \cite{Repo}. A derivation is a map $D:\C\to\C$ with $D(x+y)=D(x)+D(y)$ and $D(xy)=xD(y)+yD(x)$; it vanishes on $\Q$, and on $\Qbar$. For a subfield $K\subseteq\C$ we say that $D$ vanishes on $K$ if $D(K)=0$.

\paragraph{The top layer.} The file \texttt{MixedTate/Dirichlet/Proof.lean} (241 lines) deduces the theorem from the statement \texttt{PolylogVelocityTheorem} of \texttt{MixedTate/Dirichlet/Velocity.lean}: for every $k\ge2$ there is a family of derivations $V_\tau$, indexed by the field automorphisms $\tau$ of $\C$, such that every $V_\tau$ vanishes on $F_1$, every difference $V_\tau-V_{\tau'}$ vanishes on the multiple zeta values, and, for every root of unity $\xi$ and every $d\ge0$,
\[
  V_\tau\bigl(\Li_{d+1}(\xi)\bigr)=
  \begin{cases}
    2(d+1)\bigl(\Li_{d+1}(\tau\xi)-(-1)^{d+1}\,\overline{\Li_{d+1}(\tau\xi)}\bigr), & d+1=k,\\
    0, & d+1\ne k.
  \end{cases}
\]
The proof has four steps. (1) A finite Fourier transform writes $L(n,\chi)$, for $\chi$ of conductor $N$, as a combination of the values $\Li_n(\zeta_N^{-a})$ with algebraic coefficients. (2) With the parity $\chi(-1)=(-1)^{n-1}$ and $\overline{\Li_n(\xi)}=\Li_n(\xi^{-1})$, the formula gives $V_\tau(L(n,\chi))=4n\,\chi(b)\,L(n,\chi)$ if $n=k$ and $0$ otherwise, where $b$ is the class modulo $N$ that describes the action of $\tau$ on the $N$-th roots of unity. (3) Distinct primitive characters give distinct characters of the absolute Galois group of $\Q$, which are linearly independent; a suitable finite combination of the $V_\tau$ is a derivation that vanishes on $F_1$, multiplies one chosen value $L(n,\chi)$ by $4n$ and annihilates all the others. (4) A family of numbers is algebraically independent over $K$ when, for each of them, some derivation vanishing on $K$ moves it and annihilates the others.

For $G$ alone the top layer is one line. Take $k=2$ and $\tau$ fixing $i$. Since $\Li_2(i)=-\pi^2/48+iG$ and $\pi\in F_1$, the formula gives $V_\tau(\Li_2(i))=4\bigl(\Li_2(i)-\overline{\Li_2(i)}\bigr)=8iG$, so $V_\tau(G)=8G\ne0$. By the following lemma this is equivalent to the transcendence of $G$ over $F_1$, so the top layer contains no information about $G$ beyond the existence of $V_\tau$.

\begin{lemma}\label{lem:der}
Let $K\subseteq\C$ be a subfield and $x\in\C$. Then $x$ is transcendental over $K$ if and only if some derivation of $\C$ vanishes on $K$ and does not vanish at $x$.
\end{lemma}

\begin{proof}
Suppose first that $D$ vanishes on $K$ and that $x$ is algebraic over $K$, with minimal polynomial $P\in K[T]$; we show $D(x)=0$. Applying $D$ to $P(x)=0$ kills the coefficients of $P$, so
\[
  P'(x)\,D(x)=0 .
\]
Since $P$ is separable, $P'(x)\ne0$, hence $D(x)=0$.

Conversely let $x$ be transcendental over $K$; we construct $D$. On $K(x)$ the derivative with respect to $x$ is a derivation $D_0$ vanishing on $K$ with $D_0(x)=1$. Let $B$ be a transcendence basis of $\C$ over $K(x)$, and extend $D_0$ to $K(x)(B)$ by $D_0(b)=0$ for $b\in B$ and the quotient rule. It remains to extend $D_0$ to the algebraic closure of $K(x)(B)$, which is $\C$. A derivation $D$ of a field $L\subseteq\C$ extends uniquely to $L(y)$, for $y$ algebraic over $L$ with minimal polynomial $Q$, by
\[
  D(y)=-\frac{Q^D(y)}{Q'(y)},
\]
where $Q^D$ is $Q$ with $D$ applied to its coefficients; Zorn's lemma gives the extension to $\C$.
\end{proof}

\paragraph{The derivations.} In the formalization a comparison system $X$ over a field $K\subseteq\Qbar$ has a period matrix $c_X$, a torsor and an algebraic group, and $X$ is called generic if the Zariski closure of $c_X$ over $K$ is the whole torsor (\texttt{Groups/RSys/Defs.lean}, \texttt{Generic}). This is the period conjecture of Grothendieck for $X$ in the form recalled in \cite[Introduction]{Mono}. For a generic system, $c_X^{-1}D(c_X)$ lies in the Lie algebra of the group for every derivation $D$ vanishing on $\Qbar$, and every element of the Lie algebra is of this form, simultaneously for compatible families (\texttt{Groups/Velocity/Lie.lean}). The class \texttt{GeometricGeneric} (\texttt{MixedTate/OneGeometric.lean}) states that all systems of a geometric class are generic; it is deduced from \texttt{MumfordTate.ArchTheorem}, which states for these systems that the Mumford--Tate group is the identity component of the group of the system and that the system is generic (\texttt{MumfordTate/G/ArchDefs.lean}, \texttt{ArchComparison}). Here the systems of the geometric class are generated, by direct sums, tensor products, duals and subquotients, from the Betti and algebraic de Rham cohomology of finite formal complexes of schemes of finite type over $\Q$ (\texttt{MumfordTate/Realization/Arch.lean}, \texttt{MixedTate/Cell/Basic.lean}); the group of a system is the smallest algebraic subgroup over $\Q$ containing the action of the Deligne torus and the matrices $c_X^{-1}\sigma(c_X)$ for the automorphisms $\sigma$ of $\C$ fixing $K$ (\texttt{Groups/RSys/Defs.lean}). The class \texttt{ArchTheorem} is proved in Lean as \texttt{ArchTheorem.assembled} (\texttt{Proofs/GeometricPeriodFields.lean}). These systems carry no $\ell$-adic realization, so \texttt{ArchTheorem} does not contain Theorem~\ref{thmC}. The derivations $V_\tau$ are obtained from Lie algebra elements of prescribed weight (\texttt{Groups/Velocity/Weight.lean}, \texttt{MixedTate/ArchVelocity.lean}). The tree of assembled theorems below \texttt{DirichletOverOne.assembled} has $279$ nodes, $194$ of them in \texttt{Proofs/GeometricPeriodFields.lean}.

\begin{observation}
We did not find the period conjecture for these geometric systems stated in prose among the twelve preprints of the release dated 11 December 2026. The preprint \cite{Mono} proves the lower bound by the dimension of the dyadic monodromy group (Theorem~\ref{thmA}), and \cite{MTpre} proves that this group equals the Mumford--Tate group for abelian varieties and for $1$-motives, and, for abelian varieties, that the transcendence degree of the periods equals the dimension of the Mumford--Tate group.
\end{observation}

\subsection*{Appendix C. Suspension of the path pair}
\setcounter{theorem}{0}
\renewcommand{\thetheorem}{C.\arabic{theorem}}
\renewcommand{\theequation}{C.\arabic{equation}}
\setcounter{equation}{0}

The pairs of Beilinson's construction are relative to divisors with crossing components, while Theorem~\ref{thmA} accepts only pairs relative to smooth divisors. This appendix removes the crossings for the pair used in Proposition~\ref{prop:pres}, by the construction of \cite[Lemma ``Suspension of the path pair'']{OddZ}; for one smooth hypersurface the construction goes back to Kaliman and Zaidenberg \cite[Proposition 4.1]{KZ}. We give a complete proof in the case we need.

Let $X=\mathbb{P}^1\setminus\{0,1,\infty\}$ over $F=\Q(i)$, $X_2=X\times X$ with coordinates $t_1,t_2$, and
\begin{equation}\label{eq:fk}
  f_0=t_1-i,\qquad f_1=t_1-t_2,\qquad f_2=t_2+1 .
\end{equation}
Let $\Delta_k=\{f_k=0\}$ and $\Delta=\Delta_0\cup\Delta_1\cup\Delta_2$. For $J\subseteq\{0,1,2\}$ nonempty, put $\Delta_J=\bigcap_{k\in J}\Delta_k$. Let
\begin{equation}\label{eq:Z}
  Z=\{(t,u,v)\in X_2\times\mathbb{A}^3\times\mathbb{A}^3:\ u_kv_k=f_k(t)\ \text{for }k=0,1,2\},
\end{equation}
with projection $p:Z\to X_2$, and $Z_\Delta=p^{-1}(\Delta)$, $Z_J=p^{-1}(\Delta_J)$. Let $Z^\circ\subseteq Z$ be the open subset where $u_0u_1u_2\ne0$. For $k=0,1,2$ let $e_k:Z\to Z$ replace $(u_k,v_k)$ by $(1,f_k(t))$ and leave the other coordinates unchanged. We use cohomology with integer coefficients unless stated otherwise.

\begin{proposition}\label{prop:susp}
$Z$ is a smooth affine variety of dimension $5$ over $F$. The maps $e_k$ commute and satisfy $e_k^2=e_k$, so $\theta=\prod_k(1-e_k^*)$ is an idempotent on $H^*(Z)$, and
\[
  H^2(X_2,\Delta)(-3)\cong\theta H^5(Z).
\]
The isomorphism is induced by algebraic maps of pairs and external products; it respects the integral Betti lattices and the mixed Hodge structures, and it is compatible with the de Rham and $\ell$-adic realizations under comparison.
\end{proposition}

\begin{lemma}\label{lem:snc}
The divisor $\Delta$ has strict normal crossings, and $Z$ is smooth and affine of dimension $5$.
\end{lemma}

\begin{proof}
The differentials $df_0=dt_1$, $df_1=dt_1-dt_2$, $df_2=dt_2$ are pairwise independent, and $\Delta_{\{0,1,2\}}$ is empty, since $f_0=f_1=f_2=0$ would give $i=-1$. So $\Delta$ has strict normal crossings.

$Z$ is closed in the affine variety $X_2\times\mathbb{A}^6$. Let $g_k=u_kv_k-f_k$, so that $dg_k=v_k\,du_k+u_k\,dv_k-df_k$. At a point of $Z$ let $J=\{k:u_k=v_k=0\}$. For $k\notin J$, $dg_k$ has a nonzero component in the coordinates $u_k,v_k$, which occur in no other $g_{k'}$. For $k\in J$, $dg_k=-df_k$ and $f_k(t)=0$, and these differentials are independent by the first part. So $dg_0,dg_1,dg_2$ are independent, and $Z$ is smooth of dimension $8-3=5$.
\end{proof}

\begin{lemma}\label{lem:closedcover}
$\theta H^*(Z_\Delta)=0$. Hence the restriction $\theta H^*(Z,Z_\Delta)\to\theta H^*(Z)$ is an isomorphism.
\end{lemma}

\begin{proof}
Each $e_k$ preserves every $Z_J$, since it does not change $t$. Let $k\in J$. On $Z_J$ we have $f_k=0$, so $u_kv_k=0$, and the identity of $Z_J$ is homotopic to $e_k$ through maps $Z_J\to Z_J$: first move $(u_k,v_k)$ to $(su_k,sv_k)$ for $s$ from $1$ to $0$, which keeps $u_kv_k=0$, then to $(s,0)$ for $s$ from $0$ to $1$, which ends at $(1,f_k)=(1,0)$. So $1-e_k^*=0$ on $H^*(Z_J)$, and $\theta=0$ on $H^*(Z_J)$ for every nonempty $J$.

The closed cover of $Z_\Delta$ by $Z_{\{0\}},Z_{\{1\}},Z_{\{2\}}$ gives a spectral sequence
\[
  E_1^{a,b}=\bigoplus_{|J|=a+1}H^b(Z_J)\Longrightarrow H^{a+b}(Z_\Delta),
\]
from the resolution of the constant sheaf on $Z_\Delta$ by the constant sheaves on the $Z_J$, as in \cite[(3.3.1)]{DG}. It is functorial for the maps $e_k$. Since $\theta$ is an idempotent, taking images under $\theta$ is exact; so $\theta E_1=0$ gives $\theta H^*(Z_\Delta)=0$. The second assertion follows from the long exact sequence of the pair $(Z,Z_\Delta)$, which is also functorial for the $e_k$.
\end{proof}

\begin{lemma}\label{lem:stalks}
The restriction $\theta H^*(Z,Z_\Delta)\to\theta H^*(Z^\circ,Z^\circ\cap Z_\Delta)$ is an isomorphism.
\end{lemma}

\begin{proof}
Let $j:Z\setminus Z_\Delta\to Z$ and $j^\circ:Z^\circ\setminus Z_\Delta\to Z^\circ$ be the inclusions, and $p^\circ=p|_{Z^\circ}$. Then
\[
  H^*(Z,Z_\Delta)=H^*(X_2,Rp_*j_!\Z),\qquad H^*(Z^\circ,Z^\circ\cap Z_\Delta)=H^*(X_2,Rp^\circ_*j^\circ_!\Z),
\]
and the restriction is induced by a map $Rp_*j_!\Z\to Rp^\circ_*j^\circ_!\Z$. Over $X_2\setminus\Delta$ every $f_k$ is nonzero, hence every $u_k$; so $Z\setminus Z_\Delta=Z^\circ\setminus Z_\Delta$, and the map is an isomorphism there. We show that both complexes have zero stalks at every point $x\in\Delta$; then the map is an isomorphism everywhere.

Let $J=\{k:f_k(x)=0\}$, which is nonempty. By Lemma~\ref{lem:snc} there is a small polydisk $B$ around $x$ in which $(f_k)_{k\in J}$ are part of a coordinate system and $f_k$ has no zero for $k\notin J$. The stalk at $x$ is the limit over such $B$ of $H^*(p^{-1}B,p^{-1}(B\cap\Delta))$. For $s\in[0,1]$ define $h_s$ on $p^{-1}B$ as follows: multiply the coordinates $f_k$, $k\in J$, of the base point by $s^2$, keeping the other coordinates; for $k\in J$ replace $(u_k,v_k)$ by $(su_k,sv_k)$; for $k\notin J$ keep $u_k$ and put $v_k=f_k/u_k$ at the new base point. Then $h_s$ preserves $p^{-1}B$ and $p^{-1}(B\cap\Delta)$, $h_1$ is the identity, and $h_0$ maps $p^{-1}B$ into $p^{-1}(B\cap\Delta)$. So the identity of the pair factors, up to homotopy, through $p^{-1}(B\cap\Delta)$, and the relative cohomology vanishes. On $Z^\circ$ the same works with $(u_k,v_k)$ replaced by $(u_k,s^2v_k)$ for $k\in J$, which keeps $u_k\ne0$.

Applying $H^*(X_2,-)$ gives an isomorphism, which commutes with the $e_k$ because they preserve $Z^\circ$ and $Z_\Delta$; apply $\theta$.
\end{proof}

\begin{lemma}\label{lem:kunneth}
For every $n$, $\theta H^n(Z^\circ,Z^\circ\cap Z_\Delta)\cong H^{n-3}(X_2,\Delta)\otimes H^1(\Gm)^{\otimes3}$.
\end{lemma}

\begin{proof}
The map $(t,u,v)\mapsto(t,u)$ is an isomorphism $Z^\circ\to X_2\times\Gm^3$, with inverse $v_k=f_k(t)/u_k$; it sends $Z^\circ\cap Z_\Delta$ to $\Delta\times\Gm^3$ and $e_k$ to the map setting the $k$-th coordinate of $\Gm^3$ to $1$. Since $H^*(\Gm)$ is free, the K\"unneth formula gives
\[
  H^n\bigl((X_2,\Delta)\times\Gm^3\bigr)=\bigoplus_{q}H^{n-q}(X_2,\Delta)\otimes H^q(\Gm^3),\qquad H^*(\Gm^3)=H^*(\Gm)^{\otimes3}.
\]
On the $k$-th factor $H^*(\Gm)$, the map $e_k^*$ factors through a point, so $1-e_k^*$ is $0$ on $H^0(\Gm)$ and the identity on $H^1(\Gm)$. Hence $\theta$ is the projection onto the summand $H^{n-3}(X_2,\Delta)\otimes H^1(\Gm)^{\otimes3}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:susp}]
Lemma~\ref{lem:snc} gives the first assertion. The $e_k$ commute and are idempotent because each acts on its own pair of coordinates by a retraction. By Lemmas~\ref{lem:closedcover}, \ref{lem:stalks} and~\ref{lem:kunneth} with $n=5$,
\[
  \theta H^5(Z)\cong\theta H^5(Z,Z_\Delta)\cong\theta H^5(Z^\circ,Z^\circ\cap Z_\Delta)\cong H^2(X_2,\Delta)\otimes H^1(\Gm)^{\otimes3}=H^2(X_2,\Delta)(-3),
\]
since $H^1(\Gm)=\Z(-1)$. Every map in this chain is induced by algebraic maps of pairs (restrictions, the isomorphism $Z^\circ\cong X_2\times\Gm^3$ and the $e_k$) and by the external product, so it is a morphism of mixed Hodge structures and corresponds under comparison to the maps induced in de Rham and $\ell$-adic cohomology. Since the Betti maps are isomorphisms, so are the others.
\end{proof}

\fussy

\end{document}